\documentclass[preprint,10pt,nopreprintline]{elsarticle}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,url}
\biboptions{sort&compress}
\journal{Journal of Computational and Applied Mathematics}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\begin{document}
\begin{frontmatter}
\title{Spectral error analysis and certification for\\mixed-precision polynomial polar iterations}
\author[aff1]{Kang Liu}
\ead{kanyo@foxmail.com}

\author[aff2]{Jianchen Hu\corref{cor}}

\cortext[cor]{Corresponding author.}

\address[aff1]{School of Future Technology, Xi'an Jiaotong University, Xi'an, China}

\address[aff2]{School of Automation Science and Engineering, Xi'an Jiaotong University, Xi'an, China}
\begin{abstract}
Polynomial iterations approximate the polar factor through matrix multiplication and are well suited to large dense problems on GPUs and TPUs. In mixed precision, contributions from the same rounding error may cancel along different paths, so that increasing precision locally can increase the final error. Perturbations introduced at different stores may also attain their largest gains in different directions. Bounding their effects separately can therefore overestimate the joint error. We exploit the spectral structure of polynomial polar iterations to derive an exact variational characterization of the worst-case first-order error and extend the analysis to certify accuracy under finite perturbations. Given only a singular value interval and a bound on matrix size, we can select a single storage precision assignment for a class of inputs and bound the minimum number of higher-precision stores required to meet a prescribed tolerance. Numerical experiments show that the bounds can be substantially tighter and that, for several higher-order iterations, the minimum number of higher-precision stores can be determined exactly under the normwise perturbation model. Code is available at \url{https://github.com/Kanyooo/PolarCert}. 
\end{abstract}
\end{frontmatter}
\thispagestyle{plain}

\section{Introduction}

Let \(X\in\mathbb R^{m\times n}\) have full row rank and set \(G:=XX^\top\). Its polar factor \(Q:=G^{-1/2}X\) satisfies \(QQ^\top=I_m\). Polynomial polar iterations approximate \(G^{-1/2}\) by a polynomial \(p\) and evaluate \(Y=p(G)X\)~\cite{bb,higham}. Because the bulk of the work consists of matrix multiplications, these methods are well suited to large dense matrices on GPUs and TPUs~\cite{pe,gns}, and have recently entered neural network training: the Muon optimizer~\cite{muon}, for instance, approximately orthogonalizes momentum matrices at every step~\cite{pe,switch}.

In mixed-precision evaluation of matrix polynomials~\cite{liu,switch}, the storage format of an intermediate matrix can be chosen independently of the operand precisions in subsequent operations. Lowering storage precision reduces memory traffic and footprint at the cost of rounding error. When memory limits allow only a subset of intermediates to be kept in higher precision, deciding which ones to protect depends on how storage rounding propagates to the output.

The classical quintic iteration of Bj\"orck and Bowie~\cite{bb} illustrates why this propagation is subtle. One step computes
\[
Y=BX, ~~ B=\frac18(15I-10G+3G^2).
\]
Suppose entrywise rounding of \(G\) introduces a symmetric perturbation \(E\), \(B\) is formed from \(G+E\), and storing \(B\) introduces a perturbation \(D\). With all other arithmetic exact, the computed output \(\widehat Y\) satisfies
\[
\widehat Y-Y = \frac18\bigl[3(GE+EG)-10E+3E^2\bigr]X+DX.
\]
Because \(E\) enters through both the square and the linear term, its two contributions can partially cancel. Near \(G=I\), for example, \(3(GE+EG)\approx 6E\), so the first-order terms inside the brackets sum to roughly \(-4E\). Restoring the exact value of \(G\) in the linear term alone removes \(-10E\) and leaves approximately \(6E\), which can increase the final error (supplement, Proposition~SM3.1). Applying norm inequalities after each operation destroys this cancellation.

Even exact accounting of all paths from a single store leaves open how perturbations from different stores interact. Here the first-order effects of \(E\) and \(D\) are governed by different linear operators whose largest gains need not occur in the same spectral direction. Summing their individual worst-case errors can therefore overestimate the joint worst case.

For a fixed polynomial and evaluation order, we measure forward error against \(p(G)X\), separating evaluation error from approximation error. To isolate storage precision, we first assume symmetry-preserving stores and exact arithmetic between stores, and incorporate arithmetic roundoff and nonsymmetric perturbations in Section~SM2.3 of the supplement. Let \(E_s\) denote the symmetric perturbation at store \(s\in\{0,\ldots,S\}\) with \(\|E_s\|_{\mathrm F}\leq\varepsilon_s\), set \(\varepsilon:=(\varepsilon_0,\ldots,\varepsilon_S)\), and let \(\mathcal L_s\) be the first-order operator mapping \(E_s\) to the output. We first characterize the joint worst-case first-order error
\[
\Gamma(\varepsilon) := \max_{\substack{E_s=E_s^\top,\ \|E_s\|_{\mathrm F}\leq\varepsilon_s\\ 0\leq s\leq S}} \left\|\sum_{s=0}^{S}\mathcal L_s(E_s)\right\|_{\mathrm F},
\]
and then derive sufficient conditions ensuring \(\|\widehat Y-p(G)X\|_{\mathrm F}\leq\tau_{\mathrm{abs}}\) under finite perturbations.

In many applications, the same polynomial is evaluated repeatedly on different inputs. Computing the spectrum of each input is rarely practical, whereas bounds on the matrix dimensions and singular values are often known in advance. We therefore seek to certify a single precision assignment for an entire input class from these bounds alone, and to determine the minimum number of higher-precision stores required to meet a prescribed tolerance.
Our analysis rests on a simple spectral property: in exact arithmetic, every symmetric matrix formed during evaluation is a polynomial in \(G\), so all exact iterates share an eigenbasis. Rounding perturbations need not commute with \(G\)~\cite{jan,thomas}, yet in this basis a bivariate polynomial in the corresponding eigenvalue pair governs the first-order propagation of each entry. This structure preserves cross-path cancellation, reduces the joint matrix problem to scalar optimization, and yields uniform bounds over a continuous spectral interval.

We make three main contributions.
\begin{enumerate}
\item \textit{Spectral propagation and joint worst-case error.} A scalar recurrence aligned with the evaluation order yields the exact maximum first-order gain of each store and characterizes when separate worst-case errors sum to the joint worst case. Two equivalent variational formulations of \(\Gamma(\varepsilon)\) reduce the matrix problem to concave maximization over a probability simplex.
\item \textit{Verifiable solver and finite error certification.} A spectral weight exchange algorithm delivers verifiable lower and upper bounds at every iteration with a relative-accuracy stopping rule. Bounding the quadratic terms from squaring extends linear propagation to finite errors across one or more successive polynomial blocks.
\item \textit{Precision selection for a class of inputs.} We reduce certification over a continuous spectral interval to joint error computations on a finite grid. Combined with explicit feasible perturbations, the resulting bounds determine the minimum number of higher-precision stores and an optimal assignment for several higher-order schemes over entire input classes.
\end{enumerate}

The remainder of the paper is organized as follows. Section~2 reviews related work. Section~3 develops spectral error propagation and the weight exchange algorithm for \(\Gamma(\varepsilon)\). Section~4 extends the analysis to finite perturbations, spectral intervals, successive blocks, and precision selection. Section~5 presents CPU and GPU experiments, and Section~6 concludes. Appendices~A and~B collect the proofs for Sections~3 and~4, and Appendices~C and~D give the grid estimates and numerical verification. The supplementary materials give worked examples for the quintic iteration (Section~SM1), further error bounds and read precision analysis (Sections~SM2 and~SM3), and experimental details (Sections~SM4 and~SM5).

\section{Related work}

For a polynomial polar iteration $X\mapsto p(G)X$ with $G=XX^\top$, the scalar map $\sigma\mapsto\sigma p(\sigma^2)$ tracks each singular value in exact arithmetic, underpinning classical convergence analyses and coefficient design~\cite{bb}. In finite precision, however, stability also depends on how the matrix operations are implemented~\cite{nh}. In inverse square root iterations for symmetric orthogonalization, for example, exact iterates commute with the initial matrix, whereas rounding can break commutativity and couple distinct eigendirections; scalar eigenvalue recurrences alone therefore cannot capture perturbation growth~\cite{jan}. The Fr\'echet derivative of a matrix function offers a natural tool for describing this coupling and has been used to analyze the sensitivity of the polar factor to input perturbations as well as perturbation propagation through repeated squaring~\cite{gl,ah}.

When only the initial Gram matrix is perturbed by $E$ and all subsequent arithmetic is exact, every equivalent evaluation order for a fixed polynomial $p$ yields the same first-order output change $L_p(G,E)X$, where $L_p$ is the Fr\'echet derivative of $p$. By contrast, perturbations introduced at intermediate stores propagate according to the specific sequence of operations that follow. Classical work on matrix polynomial evaluation has focused primarily on minimizing matrix multiplications~\cite{ps}, while computation graphs provide a unified framework for comparing both arithmetic cost and rounding error across schemes~\cite{jar,log}. In mixed precision, the evaluation order also determines where lower precision can be used safely: when coefficient magnitudes decay rapidly with degree, parts of the Paterson--Stockmeyer scheme can be evaluated in reduced precision without violating a prescribed forward error bound~\cite{liu}. In polar iterations that repeatedly reuse intermediate matrices, cancellation between multiple paths originating from the same perturbation further shapes the final error.

Neural network training provides a practical motivation. Optimizers such as Muon orthogonalize momentum matrices at every training step, making both reduced precision and lower multiplication counts directly valuable~\cite{muon}. Recent work has improved efficiency from two complementary angles: optimizing polynomial coefficients to reduce the maximum approximation error over a spectral interval for a fixed iteration count~\cite{pe}, and using recurrences on the Gram matrix to replace some rectangular products with smaller square ones~\cite{gns}. Concurrent work on Polar Switch~\cite{switch} selects polynomials and evaluation schemes under a computational budget and scalar rounding constraints. While this scalar model tracks error propagation along individual singular directions, it omits additive matrix storage perturbations and the resulting loss of commutativity. At the matrix level, Thomas~\cite{thomas} used divided differences to analyze output sensitivity to a stored Gram matrix and bounded commutator norms along the recurrence. Yet even when the sensitivity of each store is known, it remains to determine whether multiple error sources can achieve their maximum gains simultaneously under separate budgets. For a fixed polynomial and evaluation order, we ask how a given spectral interval controls this joint amplification and how many higher-precision stores suffice for every input in the interval.

In the first-order approximation, this problem admits a clear geometric interpretation: linear propagation maps each Frobenius norm ball to an ellipsoid in the output space, so the admissible output perturbations form their Minkowski sum, and the joint worst-case error is the radius of the smallest origin-centered ball containing that sum. Outer ellipsoidal approximations provide computable upper bounds~\cite{dur}; more generally, concatenating the propagation operators recasts the problem as an induced matrix norm from a product of Euclidean balls to a Euclidean space, which admits a semidefinite relaxation~\cite{jkn}. Because the output ellipsoids in our setting share their principal axes, this relaxation is exact and reduces to concave maximization over a probability simplex (Appendix~A). The resulting objective matches a spectral criterion from optimal experimental design~\cite{sag}, allowing us to solve it via pairwise Frank--Wolfe exchanges~\cite{fw} while extracting verifiable lower and upper bounds from two equivalent variational representations. We next derive these common spectral coordinates from the evaluation order and show how they enter finite error certification.

\section{Spectral error propagation and the joint worst case}

Let \(X\in\mathbb R^{m\times n}\) have full row rank, set \(G=XX^\top\), and denote the exact output by \(Y=p(G)X\). We address two questions in this section. First, how large is the first-order effect of a perturbation \(E_s\) introduced at a single store? Second, when several stores satisfy separate bounds \(\|E_s\|_{\mathrm F}\leq\varepsilon_s\), what is the largest first-order output error they can produce together?

We first use the spectral decomposition of \(G\) to reduce the propagation of a single perturbation to scalar recurrences. Exploiting the common spectral coordinates of the resulting operators, we then derive two equivalent representations of the joint worst-case error and construct an exchange algorithm with verifiable bounds. Proofs for this section are collected in Appendix~A.

\subsection{Propagation from a single store}

Index the matrices \(B_0,\ldots,B_S\) in order of writing, with \(B_0:=G\) and \(B_S=p(G)\), assigning a new index to each overwrite. The iterations considered here are built from squares and linear combinations of symmetric matrices, a structure shared by both the classical quintic and higher-order polynomial polar iterations. Each step takes the form
\begin{equation}\label{eq:evaluation}
B_t = a_t B_{i_t}^{\,2} + \sum_{r<t}b_{tr}B_r + c_tI, ~~ i_t<t,~ 1\leq t\leq S,
\end{equation}
where \(a_t=0\) corresponds to a pure linear combination. Denote the scalar polynomial associated with \(B_t\) by \(\beta_t\), so that \(B_t=\beta_t(G)\) with
\[
\beta_0(x):=x, ~~ \beta_t(x):=a_t\beta_{i_t}(x)^2+\sum_{r<t}b_{tr}\beta_r(x)+c_t.
\]
Write the spectral decomposition of \(G\) as \(G=P\Lambda P^\top\) with orthogonal \(P\) and \(\Lambda:=\operatorname{diag}(\lambda_1,\ldots,\lambda_m)\), where \(\lambda_i>0\) because \(X\) has full row rank. Every exact iterate is then diagonalized in the same eigenbasis: \(B_t=P\beta_t(\Lambda)P^\top\).

Now fix a store \(s\), replace \(B_s\) by \(B_s+\theta E_s\) with \(E_s=E_s^\top\), and complete the evaluation in the original order. Denoting the resulting output by \(Y_s(\theta)\), we define the linear operator
\[
\mathcal L_s(E_s) := \left.\frac{\mathrm dY_s(\theta)}{\mathrm d\theta}\right|_{\theta=0},
\]
which describes the first-order effect of store \(s\) on the output.

To evaluate \(\mathcal L_s\), define for scalars \(x,y\) the propagation coefficient \(h_{t,s}(x,y)\) by setting \(h_{t,s}:=0\) for \(t<s\) and \(h_{s,s}:=1\), and recurring for \(t>s\) according to
\begin{equation}\label{eq:recurrence}
h_{t,s}(x,y) := a_t\bigl[\beta_{i_t}(x)+\beta_{i_t}(y)\bigr]h_{i_t,s}(x,y) + \sum_{r<t}b_{tr}h_{r,s}(x,y).
\end{equation}
Write \(H_s(x,y):=h_{S,s}(x,y)\).

\textbf{Proposition 3.1 (Propagation from a single source).} Let \(\lambda_1,\ldots,\lambda_m\) be the eigenvalues of \(G\) and set \(\widetilde E_s:=P^\top E_sP\). The first-order contribution of store \(s\) to the output is
\begin{equation}\label{eq:source}
\mathcal L_s(E_s)=PM_sP^\top X, ~~ (M_s)_{ij} := H_s(\lambda_i,\lambda_j)(\widetilde E_s)_{ij}.
\end{equation}

Proposition~3.1 reduces matrix error propagation to a scalar recurrence for each eigenvalue pair \((\lambda_i,\lambda_j)\). In particular, when \(\lambda_i\ne\lambda_j\), the entry \((\widetilde E_s)_{ij}\) captures coupling between distinct eigendirections, and \eqref{eq:recurrence} treats these off-diagonal components on the same footing as diagonal ones.

For the quintic iteration from the introduction,
\[
B_0=G, ~~ B_1=\frac18(15I-10B_0+3B_0^2), ~~ Y=B_1X,
\]
equation \eqref{eq:recurrence} gives
\[
H_0(x,y)=\frac{3(x+y)-10}{8}, ~~ H_1(x,y)=1.
\]
Here \(3(x+y)/8\) arises from the square and \(-10/8\) from the linear term. Because both originate from the same store, their algebraic sum determines the gain along this spectral direction, and \eqref{eq:recurrence} preserves such cancellation throughout the evaluation.

More generally, every coefficient in \eqref{eq:recurrence} is a symmetric bivariate polynomial. If \(\ell\) squares have been performed through store \(t\), induction in \eqref{eq:evaluation} and \eqref{eq:recurrence} gives
\begin{equation}\label{eq:degrees}
\deg\beta_t\leq 2^\ell, ~~ \deg h_{t,s}\leq 2^\ell-1,
\end{equation}
where the second bound refers to total degree.

\subsection{Amplification from one store to the rectangular output}

Equation \eqref{eq:source} tracks perturbations up to \(p(G)\); to measure the error in \(p(G)X\), we must also account for how right multiplication by \(X\) scales each spectral direction.

For any symmetric \(M\), the identity \(XX^\top=G\) gives
\begin{equation}\label{eq:gram-gains}
\|PMP^\top X\|_{\mathrm F}^2 = \operatorname{tr}(M^2\Lambda) = \sum_i\lambda_iM_{ii}^2 + \sum_{i<j}(\lambda_i+\lambda_j)M_{ij}^2,
\end{equation}
whereas
\[
\|M\|_{\mathrm F}^2 = \sum_iM_{ii}^2+2\sum_{i<j}M_{ij}^2.
\]
In a Frobenius-orthonormal basis of the space of symmetric matrices, right multiplication by \(X\) therefore has gains
\[
\omega_{ii} := \sqrt{\lambda_i}, ~~ \omega_{ij} := \sqrt{\frac{\lambda_i+\lambda_j}{2}} ~ (i<j).
\]
Ordering the \(N:=m(m+1)/2\) index pairs \((i,j)\) with \(i\leq j\) arbitrarily and identifying them with \(q\in\{1,\ldots,N\}\), we represent a symmetric matrix \(M\) by its diagonal entries \(M_{ii}\) and scaled off-diagonal entries \(\sqrt2M_{ij}\), forming a coordinate vector whose Euclidean norm equals \(\|M\|_{\mathrm F}\).

Define \(k_{sq} := \omega_{ij}H_s(\lambda_i,\lambda_j)\) for \(q=(i,j)\). Here \(H_s(\lambda_i,\lambda_j)\) captures propagation through the remaining polynomial operations and \(\omega_{ij}\) accounts for right multiplication by \(X\), so their product gives the complete first-order coefficient from store \(s\) to the rectangular output.

\textbf{Corollary 3.2 (Maximum gain of one source).} The induced Frobenius norm for store \(s\) is
\[
\kappa_s := \max_{\substack{E=E^\top\\ \|E\|_{\mathrm F}=1}}\|\mathcal L_s(E)\|_{\mathrm F} = \max_q|k_{sq}|.
\]

Consequently, if store \(s\) satisfies \(\|E_s\|_{\mathrm F}\leq\varepsilon_s\), the largest first-order output error it can produce on its own is \(\varepsilon_s\kappa_s\).

\subsection{The joint worst case for multiple stores}

Now consider perturbations at all stores satisfying \(E_s=E_s^\top\) and \(\|E_s\|_{\mathrm F}\leq\varepsilon_s\) for \(0\leq s\leq S\), with no further coupling between budgets. Define the joint worst-case first-order output error by
\begin{equation}\label{eq:joint}
\Gamma(\varepsilon) := \max_{\substack{E_s=E_s^\top\\ \|E_s\|_{\mathrm F}\leq\varepsilon_s}}\left\|\sum_{s=0}^{S}\mathcal L_s(E_s)\right\|_{\mathrm F}.
\end{equation}
The triangle inequality and Corollary~3.2 yield the separate bound \(\Gamma(\varepsilon)\leq\sum_{s=0}^{S}\varepsilon_s\kappa_s\), which allows each source to choose its own maximizing direction. To compute \eqref{eq:joint} exactly, we instead fix a unit output direction, maximize each source's contribution along that direction, and then maximize over all directions.

We now establish two equivalent formulations. Omit stores with zero budget or zero gain, and let \(\mathcal I\) denote the remaining index set of size \(r\). If \(r=0\), then \(\Gamma(\varepsilon)=0\). For the variational formulas and the exchange analysis below, assume \(r>0\). For a positive integer \(d\), write
\[
\Delta_d := \left\{w\in\mathbb R^d: w_j\geq0,\ \sum_{j=1}^{d}w_j=1\right\},
\]
and let \(\Delta_d^\circ\) denote its strictly positive elements.

\textbf{Theorem 3.3 (Joint worst-case error under independent budgets).} For the spectral propagation coefficients \(k_{sq}\) of Section~3.2,
\begin{equation}\label{eq:primal}
\Gamma(\varepsilon) = \max_{w\in\Delta_N}\sum_{s\in\mathcal I}\varepsilon_s\sqrt{\sum_{q=1}^{N}k_{sq}^{\,2}w_q}.
\end{equation}
Equivalently,
\begin{equation}\label{eq:dual}
\Gamma(\varepsilon)^2 = \inf_{\alpha\in\Delta_r^\circ}\max_{1\leq q\leq N}\sum_{s\in\mathcal I}\frac{\varepsilon_s^2 k_{sq}^{\,2}}{\alpha_s}.
\end{equation}

The two representations play complementary computational roles. In \eqref{eq:primal}, \(w_q\) gives the squared component at coordinate \(q\) of a unit output direction, so any feasible \(w\) yields a lower bound on \(\Gamma(\varepsilon)\). In \eqref{eq:dual}, \(\alpha_s\) assigns weights to the error sources, so any strictly positive normalized \(\alpha\) yields an upper bound on \(\Gamma(\varepsilon)^2\).

They also characterize when the separate bound is exact.

\textbf{Corollary 3.4 (Equality in the separate bound).} For each \(s\in\mathcal I\), define \(\mathcal Q_s := \operatorname*{arg\,max}_{1\leq q\leq N}|k_{sq}|\). Then \(\Gamma(\varepsilon) = \sum_{s\in\mathcal I}\varepsilon_s\kappa_s\) if and only if
\begin{equation}\label{eq:equality}
\bigcap_{s\in\mathcal I}\mathcal Q_s \ne \varnothing.
\end{equation}

For the quintic iteration of Section~3.1, take \(G=\operatorname{diag}(1/3,1)\). In the order \((1,1),(1,2),(2,2)\), the squared gains are
\[
(k_{0q}^2)_q=\left(\tfrac13,\tfrac38,\tfrac14\right), ~~
(k_{1q}^2)_q=\left(\tfrac13,\tfrac23,1\right).
\]
The perturbation in \(G\) has its largest gain on \((1,2)\), while the perturbation in \(B_1\) has its largest gain on \((2,2)\). No output direction maximizes both contributions, so the separate bound is strict whenever both budgets are positive. For instance, with \(\varepsilon_0=1\) and \(\varepsilon_1=\sqrt{3/8}\), the joint worst case is \(\sqrt5/2\), compared with the separate bound \(\sqrt{3/2}\) (Example~SM1.2).

In polynomial polar iterations, the number \(r\) of active sources is determined by the stores in the evaluation, whereas the number \(N\) of coordinates grows with the matrix order. We next exploit \eqref{eq:primal} to adjust weights directly over the spectral coordinates while maintaining verifiable bounds on \(\Gamma(\varepsilon)\).

\subsection{An exchange algorithm for the joint worst-case error}

With \(A_{sq}:=\varepsilon_s^2k_{sq}^2\), let \(a_q\in\mathbb R^r\) denote column \(q\) of \(A\), and define
\[
\ell_s(w) := \sqrt{(Aw)_s} = \sqrt{\sum_q A_{sq}w_q}, ~~ F(w) := \sum_{s\in\mathcal I}\ell_s(w).
\]
By Theorem~3.3, we seek
\begin{equation}\label{eq:simplex}
\Gamma(\varepsilon) = \max_{w\in\Delta_N}F(w).
\end{equation}
Because the square root is concave on \([0,\infty)\), \(F\) is concave on the simplex. Each \(w_q\) is the weight placed on spectral coordinate \(q\) by the output direction.

\textbf{Proposition 3.5 (Sparse optimal weights).} With \(r\) active sources, \eqref{eq:simplex} admits an optimal solution \(w^\star\) satisfying
\begin{equation}\label{eq:sparsity}
|\operatorname{supp}(w^\star)|\leq r.
\end{equation}

Even when the number of spectral coordinates is large, a worst-case output direction can therefore be supported on very few of them—for instance, at most seven coordinates when there are seven active stores. This motivates starting from a small support and adjusting it iteratively.

\subsubsection*{Verifiable bounds}

We first quantify how close a feasible weight vector is to optimality. For any \(w\in\Delta_N\), set \(L(w):=F(w)\). When all \(\ell_s(w)>0\), define
\begin{equation}\label{eq:weights}
\alpha_s(w) := \frac{\ell_s(w)}{F(w)}.
\end{equation}
By \eqref{eq:dual}, the corresponding upper bound is
\begin{equation}\label{eq:upper}
U(w) := \sqrt{\max_q\sum_s\frac{A_{sq}}{\alpha_s(w)}},
\end{equation}
so that \(L(w)\leq\Gamma(\varepsilon)\leq U(w)\). Computing this upper bound is closely linked to the gradient of \(F\).

\textbf{Proposition 3.6 (Bounds and optimality gap).} Let \(w\in\Delta_N\) satisfy \(\ell_s(w)>0\) for all active sources. Then
\begin{equation}\label{eq:gradient-bound}
U(w)^2 = 2F(w)\max_q\frac{\partial F(w)}{\partial w_q}.
\end{equation}
Moreover,
\begin{equation}\label{eq:gap}
U(w)^2-L(w)^2 = 2F(w)\Bigl(\max_q\frac{\partial F(w)}{\partial w_q}-\langle w,\nabla F(w)\rangle\Bigr).
\end{equation}
In particular, if \(w\) is optimal, then \(L(w)=U(w)=\Gamma(\varepsilon)\).

The expression in parentheses in \eqref{eq:gap} is the Frank--Wolfe optimality gap. Proposition~3.6 thus provides both bounds alongside each evaluation of the objective and gradient. Given a relative tolerance \(\eta>0\), we terminate when
\begin{equation}\label{eq:stopping}
\frac{U(w)-L(w)}{U(w)}\leq\eta,
\end{equation}
and use the verified upper endpoint \(U(w)\) in subsequent certification.

\subsubsection*{Exchanging weight between spectral coordinates}

Let \(w\) be the current iterate with gradient \(g:=\nabla F(w)\). Shifting a small amount of weight from coordinate \(j\) to coordinate \(i\) changes the objective to first order by
\(F\bigl(w+\gamma(e_i-e_j)\bigr)-F(w) = \gamma(g_i-g_j)+o(\gamma)\),
where \(e_i\) and \(e_j\) denote coordinate vectors. We therefore transfer weight from a coordinate with the smallest gradient on the current support to one with the largest gradient overall. Following the pairwise Frank--Wolfe rule~\cite{fw}, we select
\begin{equation}\label{eq:selection}
q^+\in\operatorname*{arg\,max}_q g_q, ~~ q^-\in\operatorname*{arg\,min}_{q:w_q>0}g_q,
\end{equation}
and update along \(e_{q^+}-e_{q^-}\) via
\begin{equation}\label{eq:exchange}
w^+ := w+\gamma(e_{q^+}-e_{q^-}), ~~ 0\leq\gamma\leq w_{q^-}.
\end{equation}
This update keeps \(w^+\) in \(\Delta_N\), and coordinate \(q^-\) drops out of the support whenever \(\gamma=w_{q^-}\).

To choose the step size, set \(v_s:=(Aw)_s\) and \(d_s:=A_{sq^+}-A_{sq^-}\). Along \eqref{eq:exchange}, the objective becomes
\begin{equation}\label{eq:line-search}
\psi(\gamma) := \sum_s\sqrt{v_s+\gamma d_s}, ~~ 0\leq\gamma\leq w_{q^-}.
\end{equation}

In numerical computation, some \(\ell_s(w)\) may vanish or approach zero. To prevent division by zero, we introduce a safeguard \(\delta>0\), set \(b_s:=\max\{\ell_s(w),\delta\}\) and \(\widetilde L:=\sum_{s\in\mathcal I}b_s\), and form
\[
\alpha_s := \frac{b_s}{\widetilde L}, ~~ g_q := \frac12\sum_{s\in\mathcal I}\frac{A_{sq}}{b_s}.
\]
Substituting \(\alpha\) into \eqref{eq:dual} yields
\begin{equation}\label{eq:safeguard}
U^2 = \max_q\sum_s\frac{A_{sq}}{\alpha_s} = \widetilde L\max_q\sum_s\frac{A_{sq}}{b_s} = 2\widetilde L\max_q g_q.
\end{equation}
Hence the vector \(g\) used to choose the exchange direction simultaneously supplies a valid upper bound: any positive \(b_s\) yields feasible normalized weights in \eqref{eq:dual}, and when \(\ell_s(w)\geq\delta\) for all \(s\), we recover \(\widetilde L=F(w)\), \(g=\nabla F(w)\), and \eqref{eq:gradient-bound}.

Algorithm~1 summarizes the procedure.

\medskip\par\noindent\begin{minipage}{\linewidth}
\small\hrule\medskip
\textbf{Algorithm 1. Joint worst-case error by spectral weight exchange}\par
\textbf{Input.} Coefficients $k_{sq}$, budgets $\varepsilon_s$, relative tolerance $\eta$, iteration limit $K\ge1$, safeguard $\delta>0$.\par
\textbf{Output.} Lower bound $L$, upper bound $U$ and relative gap $\rho$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Set $A_{sq}\gets\varepsilon_s^2k_{sq}^2$, remove zero rows, and denote column $q$ of $A$ by $a_q$.
\item If no rows remain, return $(0,0,0)$.
\item Choose $q_0\in\arg\max_q\sum_s\sqrt{A_{sq}}$.
\item Set $w\gets e_{q_0}$ and $v\gets a_{q_0}$.
\item \textbf{For} $k=1,\ldots,K$ \textbf{do}
\begin{enumerate}\setlength{\itemsep}{1pt}
\item $\ell_s\gets\sqrt{v_s}$ and $b_s\gets\max\{\ell_s,\delta\}$ for each $s$.
\item $L\gets\sum_s\ell_s$ and $\widetilde L\gets\sum_s b_s$.
\item $g_q\gets\frac12\sum_s A_{sq}/b_s$ for each $q$.
\item Choose $q^+\in\arg\max_q g_q$.
\item $U\gets\sqrt{2\widetilde L\,g_{q^+}}$ and $\rho\gets(U-L)/U$.
\item If $\rho\leq\eta$ or $k=K$, break.
\item Choose $q^-\in\arg\min_{q:w_q>0}g_q$.
\item If $g_{q^+}\leq g_{q^-}$, break.
\item $d\gets a_{q^+}-a_{q^-}$.
\item Choose $\gamma\in\arg\max_{0\leq t\leq w_{q^-}}\sum_s\sqrt{v_s+td_s}$.
\item $w_{q^+}\gets w_{q^+}+\gamma$, $w_{q^-}\gets w_{q^-}-\gamma$, $v\gets v+\gamma d$.
\end{enumerate}
\item \textbf{End for.}
\item Verify \eqref{eq:primal} and \eqref{eq:dual} using $w$ and $\alpha_s=b_s/\widetilde L$, and recompute $\rho$.
\item Return $(L,U,\rho)$.
\end{enumerate}
\hrule\end{minipage}\medskip\par

\textbf{Proposition 3.7 (Convergence of exact exchanges).}
Suppose \(r>0\), \(w^{(0)}\in\Delta_N\), and \(Aw^{(0)}>0\). With the exact gradient and exact line search, iterating \eqref{eq:selection}--\eqref{eq:line-search} gives \(F(w^{(k)})\uparrow\Gamma(\varepsilon)\) and \(U(w^{(k)})-L(w^{(k)})\to0\). Appendix~A gives the proof and details of the line search.

If the initial vertex has a zero component in \(Aw^{(0)}\), mixing it with any positive fraction of the uniform distribution ensures positivity. For the safeguarded implementation, the final verification determines the accuracy attained.

\subsubsection*{Cost and numerical verification}

Given the matrix \(A\), the main cost per iteration is computing \(g=\frac12A^\top b^{-1}\) (where \(b^{-1}\) denotes componentwise reciprocals), which by \eqref{eq:safeguard} also yields the upper bound in \(O(rN)\) operations. Because each exchange modifies only two coordinates, the update \(v^+=v+\gamma(a_{q^+}-a_{q^-})\) maintains \(v=Aw\) in \(O(r)\) operations, and each objective or derivative evaluation in the line search likewise costs \(O(r)\). For a fixed spectrum and evaluation order, the coefficients \(k_{sq}\) can be reused across different budgets and precision assignments.

When \(G\) has only \(d\) distinct eigenvalues, coordinates sharing the same eigenvalue pair (including off-diagonal coordinates within a repeated eigenspace, where \(\omega_{ij}=\sqrt{\lambda_i}\)) have identical propagation coefficients, so merging their weights leaves both optimal values in \eqref{eq:primal} and \eqref{eq:dual} unchanged. Retaining only \(N_d:=d(d+1)/2\) distinct coordinates reduces both storage and gradient cost per iteration to \(O(rd^2)\). When the number of distinct eigenvalues is large, constructing the spectral propagation coefficients may itself account for a substantial fraction of the computational cost.

In finite precision, Algorithm~1 produces candidate weights \(w\) and \(\alpha\) that are independently verified against \eqref{eq:primal} and \eqref{eq:dual} before returning. Given enclosures of the squared coefficients, normalizing the candidates and rounding the lower bound downward and the upper bound upward produces a verified interval containing \(\Gamma(\varepsilon)\). Even if the iteration terminates early, this verified upper endpoint remains valid for the finite error analysis.

With the worst-case first-order error in hand, we turn to finite perturbations. Squaring a perturbed matrix introduces a quadratic term, \((B+D)^2-B^2=BD+DB+D^2\): equation \eqref{eq:recurrence} already accounts for \(BD+DB\), while \(D^2\) originates at the square and propagates along the same subsequent paths as a perturbation at that store. This observation allows us to reuse both the propagation recurrences and the joint solver. In the next section, we bound the perturbation entering each square to obtain finite error bounds for a given precision assignment.

\section{Finite error bounds and precision selection}

Section~3 characterized the maximum first-order output error under independent perturbation budgets. Extending this analysis to a finite mixed-precision assignment introduces two further effects: each matrix square generates a quadratic perturbation that feeds into subsequent operations, and the rounding error at each store depends on the magnitude of the matrix being written, which already incorporates errors accumulated earlier.

In this section we derive an exact decomposition for finite storage errors and use the spectral propagation recurrences of Section~3 to determine error budgets sequentially. We then extend certification to continuous spectral intervals and successive polynomial blocks, and show how to bracket the minimum number of higher-precision stores required to meet a prescribed tolerance. Proofs for this section are collected in Appendix~B, with the spectral interval estimates in Appendix~C.

\subsection{Propagation of finite storage errors}

Using the notation of \eqref{eq:evaluation}, let \(B_t\) denote the exact matrix at store \(t\), let \(Z_t\) denote the result computed from previously stored matrices before rounding, and let \(\widehat B_t\) denote the matrix actually stored. Thus \(Z_0:=G\), and for \(1\leq t\leq S\),
\[
Z_t := a_t\widehat B_{i_t}^{\,2} + \sum_{r<t}b_{tr}\widehat B_r + c_tI.
\]
Define the local rounding error at store \(t\) by \(E_t := \widehat B_t - Z_t\) and the accumulated error after store \(t\) by \(\Delta_t := \widehat B_t - B_t\). We assume symmetry-preserving stores and exact arithmetic between stores as well as in the final multiplication by \(X\). Because \(G\) is symmetric and each step forms squares and linear combinations of symmetric matrices, \(Z_t\), \(\widehat B_t\), \(E_t\), and \(\Delta_t\) all remain symmetric by induction.

To relate the local and accumulated errors at step \(t\in\{1,\ldots,S\}\), note that the squaring operand is \(\widehat B_{i_t}=B_{i_t}+\Delta_{i_t}\). Expanding \(Z_t\), subtracting \(B_t\), and adding \(E_t=\widehat B_t-Z_t\) gives
\begin{equation}\label{eq:finite-recurrence}
\Delta_t = a_t\bigl(B_{i_t}\Delta_{i_t}+\Delta_{i_t}B_{i_t}\bigr) + \sum_{r<t}b_{tr}\Delta_r + \underbrace{a_t\Delta_{i_t}^{\,2}+E_t}_{F_t}.
\end{equation}
The first two terms on the right-hand side match the linear recurrence of Proposition~3.1. Because the quadratic perturbation \(a_t\Delta_{i_t}^{\,2}\) and the local rounding error \(E_t\) enter subsequent operations at the same store, we merge them into a single symmetric perturbation \(F_t\).

\textbf{Theorem 4.1 (Finite error decomposition).} Let \(\mathcal L_s\) be the propagation operator from store \(s\) to the output in Proposition~3.1, and define \(F_0 := E_0\) and \(F_t := a_t\Delta_{i_t}^{\,2}+E_t\) for \(1\leq t\leq S\). Then the output error satisfies
\begin{equation}\label{eq:decomposition}
\widehat Y-Y = \sum_{s=0}^{S}\mathcal L_s(F_s).
\end{equation}
Moreover, suppose \(\|E_t\|_{\mathrm F}\leq\varepsilon_t\) and \(\|\Delta_t\|_{\mathrm F}\leq d_t\) for all \(0\leq t\leq S\), and define \(q_0:=0\), \(q_t:=|a_t|d_{i_t}^{\,2}\) for \(1\leq t\leq S\), and \(v_t:=q_t+\varepsilon_t\) for \(0\leq t\leq S\). Then the joint worst-case error \eqref{eq:joint} yields
\begin{equation}\label{eq:finite-bound}
\|\widehat Y-Y\|_{\mathrm F} \leq \Gamma(v_0,\ldots,v_S).
\end{equation}

The decomposition \eqref{eq:decomposition} is exact for finite perturbations: although each operator \(\mathcal L_s\) is defined by a first derivative, the effective perturbations \(F_s\) absorb all higher-order terms created by squaring.

Equation \eqref{eq:finite-bound} reduces finite error bounding to determining the radii \(v_t\). Because the quadratic budget \(q_t\) depends on the square of the incoming accumulated error bound \(d_{i_t}\), later certificates are sensitive to the tightness of earlier bounds.

\subsection{Certification of a storage precision assignment}

Given the eigenvalues of \(G\) and the floating-point format assigned to each store, we compute the radii in Theorem~4.1 sequentially in order of writing.

At step \(t\), take the symmetric matrix \(B_t\) as the current target. By the same argument as in Theorem~3.3—with \(k_{sq}\) replaced by \(h_{t,s}(\lambda_i,\lambda_j)\) for \(q=(i,j)\), since there is no right multiplication by \(X\)—the largest Frobenius-norm linear contribution to \(B_t\) from symmetric perturbations \(F_0,\ldots,F_{t-1}\) satisfying \(\|F_s\|_{\mathrm F}\leq v_s\) is
\[
\Gamma_t(v_0,\ldots,v_{t-1}) := \max_{\substack{w_{ij}\geq0\\ \sum_{i\leq j}w_{ij}=1}}\sum_{s=0}^{t-1}v_s\left(\sum_{i\leq j}h_{t,s}(\lambda_i,\lambda_j)^2w_{ij}\right)^{1/2}.
\]
The factors \(\omega_{ij}\) induced by right multiplication by \(X\) enter only at the final rectangular output.

\subsubsection*{Storage formats and local budgets}

The format chosen at store \(t\) governs the local rounding error introduced on writing. Under rounding to nearest without overflow, each scalar entry satisfies \(|\operatorname{fl}_t(z)-z|\leq u_t|z|+\nu_t\), where \(u_t\) is the unit roundoff and \(\nu_t\) accounts for rounding in the subnormal range. For IEEE binary formats with gradual underflow~\cite{ieee}, these parameters are

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccc@{}}\toprule
Format & $u_t$ & $\nu_t$\\\midrule
FP16 & \(2^{-11}\) & \(2^{-25}\)\\
FP32 & \(2^{-24}\) & \(2^{-150}\)\\
\bottomrule\end{tabular}\end{center}

Applying the scalar bound entrywise to \(Z_t\in\mathbb R^{m\times m}\) and using the triangle inequality for the Frobenius norm motivates the normwise storage perturbation model
\begin{equation}\label{eq:model}
\|E_t\|_{\mathrm F} \leq u_t\|Z_t\|_{\mathrm F}+m\nu_t, ~~ E_t=E_t^\top ~ (0\leq t\leq S),
\end{equation}
where each \(Z_t\) is formed via \eqref{eq:evaluation} from the previously stored matrices. If \(r_t\) bounds the accumulated error immediately before store \(t\), so that \(\|Z_t-B_t\|_{\mathrm F}\leq r_t\), then \(\|Z_t\|_{\mathrm F}\leq\|B_t\|_{\mathrm F}+r_t\). We may therefore set the local budget to
\begin{equation}\label{eq:rounding}
\varepsilon_t := u_t(V_t+r_t)+m\nu_t,
\end{equation}
where
\[
V_t := \|B_t\|_{\mathrm F} = \left(\sum_{i=1}^{m}\beta_t(\lambda_i)^2\right)^{1/2}
\]
is computed directly from scalar polynomial evaluations on the spectrum of \(G\). Letting \(\Omega_t\) denote the largest finite positive number representable in the format at store \(t\), the condition \(V_t+r_t\leq\Omega_t\) also suffices to guarantee that store \(t\) does not overflow.

\subsubsection*{Stepwise certification}

Combining linear propagation from earlier stores, the current quadratic term, and the new rounding error yields a single recurrence.

\textbf{Proposition 4.2 (Stepwise certification).} Given the spectrum of \(G\) and a storage precision assignment, initialize \(r_0:=0\), \(q_0:=0\), and \(d_0:=v_0:=\varepsilon_0:=u_0\|G\|_{\mathrm F}+m\nu_0\). For \(t=1,\ldots,S\), compute
\begin{equation}\label{eq:radii}
\begin{aligned}
q_t &:= |a_t|d_{i_t}^{\,2},\\
r_t &:= \Gamma_t(v_0,\ldots,v_{t-1})+q_t,\\
\varepsilon_t &:= u_t(V_t+r_t)+m\nu_t,\\
d_t &:= r_t+\varepsilon_t,\\
v_t &:= q_t+\varepsilon_t.
\end{aligned}
\end{equation}
If \(V_t+r_t\leq\Omega_t\) holds for every \(t=0,\ldots,S\), then no store overflows and
\[
\|Z_t-B_t\|_{\mathrm F}\leq r_t, ~~ \|\widehat B_t-B_t\|_{\mathrm F}\leq d_t, ~~ \|F_t\|_{\mathrm F}\leq v_t.
\]
In particular, if
\begin{equation}\label{eq:certificate}
\Gamma(v_0,\ldots,v_S)\leq\tau_{\mathrm{abs}},
\end{equation}
then the assignment guarantees \(\|\widehat Y-Y\|_{\mathrm F}\leq\tau_{\mathrm{abs}}\).

The radii \(d_t\) and \(v_t\) play distinct roles in \eqref{eq:radii}: whenever matrix \(t\) is squared in a later step, \(d_t\) bounds the resulting quadratic perturbation, whereas the individual budgets \(v_s\) serve as inputs to the joint problem bounding the combined linear contribution of earlier stores. Each \(\Gamma_t\) can be evaluated by Algorithm~1; because certification requires only verified upper bounds in \eqref{eq:radii} and \eqref{eq:certificate}, the exchange loop may terminate as soon as the upper endpoint suffices.

\subsubsection*{Where to solve the joint problem}

Proposition~4.2 solves a joint problem at every step, but when many stores are present, cheaper separate bounds may be used at intermediate steps. Define the separate bounds at matrix \(t\) and at the final rectangular output by
\[
\Sigma_t(v_0,\ldots,v_{t-1}) := \sum_{s=0}^{t-1}v_s\max_{i\leq j}|h_{t,s}(\lambda_i,\lambda_j)|, ~~ \Sigma(v_0,\ldots,v_S) := \sum_{s=0}^{S}v_s\kappa_s.
\]
By Corollary~3.2 and Theorem~3.3, for any nonnegative budget vectors we have \(\Gamma_t(v_0,\ldots,v_{t-1})\leq\Sigma_t(v_0,\ldots,v_{t-1})\) and \(\Gamma(v_0,\ldots,v_S)\leq\Sigma(v_0,\ldots,v_S)\). This gives three variants within the same recurrence:

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccc@{}}\toprule
Method & Intermediate steps & Output\\\midrule
Separate & \(\Sigma_t\) & \(\Sigma\)\\
Joint at output & \(\Sigma_t\) & \(\Gamma\)\\
Stepwise joint & \(\Gamma_t\) & \(\Gamma\)\\
\bottomrule\end{tabular}\end{center}

Denote the resulting finite error bounds by \(\mathcal B_{\mathrm{sep}}\), \(\mathcal B_{\mathrm{out}}\), and \(\mathcal B_{\mathrm{step}}\), respectively.

\textbf{Corollary 4.3 (Comparison of finite bounds).} For a fixed spectrum, evaluation order, and choice of storage precisions, if all three variants satisfy \(V_t+r_t\leq\Omega_t\) at every store, then
\[
\mathcal B_{\mathrm{step}} \leq \mathcal B_{\mathrm{out}} \leq \mathcal B_{\mathrm{sep}}.
\]

Output-only joint optimization invokes Algorithm~1 just once, whereas stepwise joint optimization also uses spectral information at intermediate steps to tighten the radii entering subsequent squares. When screening many candidate assignments, one can therefore evaluate cheaper bounds first and invoke tighter ones only on assignments that remain uncertified.

\textbf{Remark (Matrix size and arithmetic roundoff).}
The Frobenius norm budget permits an error to concentrate in a single eigendirection, in which case \(\|\Delta_{i_t}^2\|_{\mathrm F}=\|\Delta_{i_t}\|_{\mathrm F}^2\). Thus the normalized quadratic budget \(q_t/\sqrt m=|a_t|\sqrt m\,(d_{i_t}/\sqrt m)^2\) can grow with \(m\) even at a fixed normalized input radius (Section~SM2.2).

If the arithmetic preceding store \(t\) introduces a symmetric error \(D_t\) with \(\|D_t\|_{\mathrm F}\leq\mu_t\), then \(F_t=a_t\Delta_{i_t}^2+D_t+E_t\) for \(t\geq1\) and \(F_0=D_0+E_0\). We initialize \(r_0=\mu_0\) and \(d_0=v_0=\mu_0+\varepsilon_0\). For \(t\geq1\) we add \(\mu_t\) to both \(r_t\) and \(v_t\) in \eqref{eq:radii}. At every store we use the updated \(r_t\) in \eqref{eq:rounding} and the overflow check. A bound on the final multiplication error adds directly to the output bound. Proposition~SM2.3 treats nonsymmetric errors.

\subsection{Certification from a spectral interval}

To select a single precision assignment before individual inputs are known, suppose the input singular values lie in \([a,b]\) with \(0\leq a<b\), so that the spectrum of \(G\) lies in \(I:=[a^2,b^2]=[\lambda_-,\lambda_+]\) (allowing positive singular values arbitrarily close to zero when \(a=0\)). We first bound the linear joint error uniformly over \(I^2\) for fixed budgets, and then embed this bound into the finite recurrence.

\subsubsection*{Joint error on a continuous interval}

For fixed nonnegative budgets \(v=(v_0,\ldots,v_S)\), define
\[
\mathcal A_s(x,y) := v_s^2\,\frac{x+y}{2}\,H_s(x,y)^2, ~~ \Gamma_I(v)^2 := \inf_{\alpha\in\Delta_r^\circ}\max_{(x,y)\in I^2}\sum_{s\in\mathcal I}\frac{\mathcal A_s(x,y)}{\alpha_s},
\]
where \(\mathcal I\) indexes the \(r\) sources for which \(\mathcal A_s\) does not vanish identically on \(I^2\) (with \(\Gamma_I(v):=0\) if \(r=0\)). By \eqref{eq:dual}, any matrix whose Gram spectrum lies in \(I\) satisfies \(\Gamma(v)\leq\Gamma_I(v)\), and the right-hand side depends only on the interval, the evaluation order, and the budgets. For an intermediate store \(t\), the same definition with \(\mathcal A_s(x,y):=v_s^2 h_{t,s}(x,y)^2\) over \(s<t\) defines \(\Gamma_{t,I}(v_0,\ldots,v_{t-1})\); for general nonsymmetric errors (supplement, Section~SM2.3), one uses ordered pairs with \(\mathcal A_s(x,y):=v_s^2 y H_s(x,y)^2\).

Checking only the interval endpoints can miss the largest gain. Return to the quintic iteration and allow the eigenvalues of \(G\) to vary over \(I=[1/3,1]\). With \(v_0=1\) and \(v_1=0\), the gain for a pair \((x,y)\) is \(\sqrt z(10-6z)/8\), where \(z=(x+y)/2\). The three endpoint pairs in Section~3.3 give at most \(\sqrt{3/8}\). Differentiation shows that the maximum \(5\sqrt5/18\) occurs at \(z=5/9\), attained by \(G=(5/9)I_m\). The following grid estimate controls the error from sampling the interval.

\textbf{Theorem 4.4 (Certification on a finite spectral grid).} Let \(p_{\!A}\) bound the total degree of every \(\mathcal A_s\). For an integer \(J>p_{\!A}/2\), let \(x_j:=(\lambda_-+\lambda_+)/2+(\lambda_+-\lambda_-)\cos(j\pi/J)/2\) (\(0\leq j\leq J\)) be the \(J+1\) Chebyshev--Lobatto points on \(I\), and let \(\Gamma_J(v)\) denote the joint value over all grid pairs \((x_i,x_j)\). Then
\begin{equation}\label{eq:mesh-factor}
\Gamma_J(v) \leq \Gamma_I(v) \leq \sec\!\left(\frac{\pi p_{\!A}}{4J}\right)\Gamma_J(v).
\end{equation}
Every matrix whose Gram spectrum lies in \(I\) satisfies \(\Gamma(v)\leq\Gamma_I(v)\). For any fixed budget vector \(v\), the supremum of \(\Gamma(v)\) over all such spectra equals \(\Gamma_I(v)\) whenever \(m\geq 2r\).

The same grid estimates apply directly to \(\Gamma_{t,I}\) at intermediate stores.

\subsubsection*{A uniform bound for a class of inputs}

Because \(V_t/\sqrt m\leq\max_{x\in I}|\beta_t(x)|\), applying the one-dimensional grid estimate of Appendix~C.2 to \(\beta_t^2\) yields the uniform upper bound
\[
\overline V_t := \sec\!\left(\frac{\pi \ell_t}{2J}\right)\max_{0\leq j\leq J}|\beta_t(x_j)|, ~~ \ell_t := \deg\beta_t < J.
\]
Suppose \(m\leq M\) and set \(h:=\sqrt M\). Throughout, barred quantities denote bounds normalized by \(\sqrt m\), and \(\overline\Gamma_{t,I}\) and \(\overline\Gamma_I\) denote verified grid upper bounds incorporating the secant factor in \eqref{eq:mesh-factor}.

\textbf{Corollary 4.5 (Uniform certification).} For a fixed precision assignment, initialize \(\bar r_0:=\bar q_0:=0\) and \(\bar d_0:=\bar v_0:=\bar\varepsilon_0:=u_0\overline V_0+h\nu_0\). For \(t=1,\ldots,S\), compute
\begin{equation}\label{eq:uniform}
\begin{aligned}
\bar q_t &:= |a_t|h\bar d_{i_t}^{\,2}, & \bar r_t &:= \overline\Gamma_{t,I}(\bar v_0,\ldots,\bar v_{t-1})+\bar q_t,\\
\bar\varepsilon_t &:= u_t(\overline V_t+\bar r_t)+h\nu_t, & \bar d_t &:= \bar r_t+\bar\varepsilon_t, ~~ \bar v_t := \bar q_t+\bar\varepsilon_t.
\end{aligned}
\end{equation}
If \(h(\overline V_t+\bar r_t)\leq\Omega_t\) holds at every store, then no input in the class overflows and \(\|\widehat Y-Y\|_{\mathrm F}/\sqrt m\leq\overline\Gamma_I(\bar v_0,\ldots,\bar v_S)\).

For a block performing \(\ell\) squares, \eqref{eq:degrees} ensures that \(p_{\!A}:=2^{\ell+1}-1\) bounds the total degree of every \(\mathcal A_s\). With six squares and \(J=512\), the grid factor in \eqref{eq:mesh-factor} is already below \(1.0193\). On this grid, both the coefficient table for a single target and one gradient evaluation in Algorithm~1 cost \(O(rJ^2)\), compared with \(O(rd^2)\) for \(d\) distinct eigenvalues. Because the grid depends only on the polynomial and interval, it can be constructed offline; applying a preselected assignment to a new input then requires only verifying that the input satisfies the class assumptions.

\subsection{Error propagation across polynomial blocks}

Consider two successive polynomial blocks \(W:=F_1(X)\) and \(Y:=F_2(W)\), where \(F_j(Z):=p_j(ZZ^\top)Z\). Suppose Corollary~4.5 certifies \(\|D\|_{\mathrm F}/\sqrt m\leq\delta\) for the first-block error \(D:=\widehat W-W\). This incoming error enters the second block through both the new Gram matrix and the final rectangular product. We bound its effect in two ways.

\subsubsection*{Direct propagation}

Suppose the singular values of the exact intermediate \(W\) lie in \([l,r]\). Expanding \(\widehat W\widehat W^\top-WW^\top=WD^\top+DW^\top+DD^\top\) yields the normalized initial error bound \(2r\delta+h\delta^2\). Applying \eqref{eq:uniform} to the second block on \(I_2:=[l^2,r^2]\) with initialization
\[
\bar r_0 := 2r\delta+h\delta^2, ~~ \bar\varepsilon_0 := u_0(\overline V_0+\bar r_0)+h\nu_0, ~~ \bar d_0 := \bar v_0 := \bar r_0+\bar\varepsilon_0
\]
bounds the accumulated error up to \(\widehat B_S\). Writing the output error as \(\widehat Y-Y=(\widehat B_S-B_S)W+\widehat B_SD\) and choosing \(P_S\geq\max_{x\in I_2}|p_2(x)|\) so that \(\|\widehat B_S\|_2\leq P_S+h\bar d_S\), we obtain the normalized bound
\[
\mathcal B_{\mathrm{dir}} := \overline\Gamma_{I_2}(\bar v_0,\ldots,\bar v_S)+(P_S+h\bar d_S)\delta.
\]

\subsubsection*{Propagation through the exact map}

Alternatively, split the total error into local evaluation error on \(\widehat W\) and exact-map sensitivity:
\[
\widehat Y-Y = \bigl[\widehat F_2(\widehat W)-F_2(\widehat W)\bigr]+\bigl[F_2(\widehat W)-F_2(W)\bigr].
\]
Since \(|\sigma_i(\widehat W)-\sigma_i(W)|\leq\|D\|_2\leq h\delta\), the singular values of \(\widehat W\) lie in \([l_\delta,r_\delta]:=[\max\{0,l-h\delta\},\,r+h\delta]\). Applying Corollary~4.5 to the second block on \(I_\delta:=[l_\delta^2,r_\delta^2]\) bounds the first term (the spectral bounds of Sections~3 and~4.1--4.3 remain valid for \(\lambda_i\geq0\)). The second term is controlled by the following Frobenius Lipschitz bound.

\textbf{Proposition 4.6 (Perturbation of a polynomial polar map).} Let \(F(X):=p(XX^\top)X\) and \(f(s):=sp(s^2)\). If the singular values of \(X_1\) and \(X_2\) lie in \([a,b]\) with \(0\leq a<b\), set
\[
L_p([a,b]) := \max_{a\leq s\leq b}\max\bigl\{|p(s^2)|,\,|p(s^2)+2s^2p'(s^2)|\bigr\}.
\]
Then \(\|F(X_1)-F(X_2)\|_{\mathrm F}\leq L_p([a,b])\|X_1-X_2\|_{\mathrm F}\).

Denoting by \(\mathcal B_{\mathrm{loc}}(I_\delta,\pi_2)\) the normalized bound from Corollary~4.5 for the second-block assignment \(\pi_2\), this splitting gives \(\mathcal B_{\mathrm{map}}:=\mathcal B_{\mathrm{loc}}(I_\delta,\pi_2)+L_{p_2}([l_\delta,r_\delta])\delta\). When both range checks pass, we retain the tighter estimate
\begin{equation}\label{eq:blocks}
\mathcal B_{\mathrm{total}} := \min\{\mathcal B_{\mathrm{dir}},\,\mathcal B_{\mathrm{map}}\},
\end{equation}
and if only one range check passes, we use that bound. Extending to additional blocks requires only the accumulated normalized error bound and an enclosure of the exact output singular values obtained by bounding \(|sp(s^2)|\) over the input interval (Appendix~C.3).

\subsection{Testing and selecting precision assignments}

The bounds of Sections~4.2--4.4 give sufficient conditions for meeting a tolerance. When an upper bound exceeds the target, every admissible perturbation sequence might still satisfy the accuracy requirement. To identify assignments that fail to guarantee the prescribed tolerance, we construct feasible finite perturbations and evaluate their output errors.

Allow a low or high format at each store and represent an assignment by \(\pi:=(\pi_0,\ldots,\pi_S)\in\{0,1\}^{S+1}\), where \(\pi_t=0\) and \(\pi_t=1\) indicate low and high precision, respectively. Let \(u_t(\pi_t)\) and \(\nu_t(\pi_t)\) (or simply \(u_t\) and \(\nu_t\) when \(\pi\) is fixed) denote the corresponding format parameters in \eqref{eq:model}. For a given input \(X\), scheme \(F\), and assignment \(\pi\), define the worst-case finite output error under \eqref{eq:model} by
\begin{equation}\label{eq:worst}
\mathcal E_{X,F}(\pi) := \sup_{\{E_t\}}\|\widehat Y-Y\|_{\mathrm F},
\end{equation}
taken over all sequences satisfying \eqref{eq:model}; if any admissible sequence causes overflow at a store, we set \(\mathcal E_{X,F}(\pi):=+\infty\). Both the upper and lower bounds below account for format ranges.

\subsubsection*{Feasible lower bounds for finite errors}

Unlike the linear lower bound \eqref{eq:primal} for independent budgets, the finite model \eqref{eq:model} lets earlier stored values govern both the admissible perturbation sizes and the quadratic terms. To bound \(\mathcal E_{X,F}(\pi)\) from below, we directly construct sequences satisfying \eqref{eq:model} while retaining all nonlinear terms.

Let \(p_j\) be a unit eigenvector of \(G\) associated with \(\lambda_j\), and consider rank-one perturbations aligned with \(p_j\):
\begin{equation}\label{eq:rank-one}
E_t := \xi_t p_jp_j^\top, ~~ 0\leq t\leq S,
\end{equation}
with real scalars \(\xi_t\). Because every perturbation acts strictly along \(p_j\), all orthogonal eigendirections follow their exact trajectories, so a single scalar recurrence determines the finite output error.

\textbf{Proposition 4.7 (Lower bound from rank-one perturbations).} Fix \(p_j\), initialize \(z_0:=\lambda_j\) and \(\widehat z_0:=z_0+\xi_0\), and for \(t=1,\ldots,S\) recur
\begin{equation}\label{eq:scalar}
\begin{aligned}
z_t &:= a_t\widehat z_{i_t}^{\,2}+\sum_{r<t}b_{tr}\widehat z_r+c_t,\\
\widehat z_t &:= z_t+\xi_t.
\end{aligned}
\end{equation}
If every store remains within its format range and
\begin{equation}\label{eq:admissible}
|\xi_t| \leq u_t\bigl(V_t^2-\beta_t(\lambda_j)^2+z_t^2\bigr)^{1/2}+m\nu_t
\end{equation}
for all \(0\leq t\leq S\), then the perturbations \eqref{eq:rank-one} satisfy \eqref{eq:model} and
\begin{equation}\label{eq:lower}
\mathcal E_{X,F}(\pi) \geq \sqrt{\lambda_j}\,\bigl|\widehat z_S-\beta_S(\lambda_j)\bigr|.
\end{equation}

Proposition~4.7 lets us search for tolerance violations using scalar arithmetic alone. Because \(\|Z_t\|_{\mathrm F}\geq\bigl(V_t^2-\beta_t(\lambda_j)^2\bigr)^{1/2}\), choosing magnitudes in advance with \(|\xi_t| \leq u_t\bigl(V_t^2-\beta_t(\lambda_j)^2\bigr)^{1/2}\) ensures that \eqref{eq:admissible} holds regardless of the error accumulated along \(p_j\), provided all stores stay within range. The spectral coefficients of Section~3 also guide the signs: taking \(\operatorname{sign}(\xi_t)=\operatorname{sign}\bigl(H_t(\lambda_j,\lambda_j)\bigr)\) (whenever \(H_t(\lambda_j,\lambda_j)\neq0\)) aligns all nonzero first-order contributions along \(p_j\). Evaluating \eqref{eq:scalar} then checks whether the resulting finite error exceeds the prescribed tolerance.

This scalar construction extends directly to successive polynomial blocks. Writing the singular value decomposition \(X=P\Sigma Q^\top\), perturbing along the same left singular vector \(p_j\) in every block preserves the two singular bases, and only the corresponding signed scalar coefficient deviates from its exact trajectory. Passing the resulting output coefficient in that direction to the next block allows \eqref{eq:model} to be verified at every store.

\subsubsection*{Bounds on the number of higher-precision stores}

Let \(\mathcal X\) be an input class—for example, all full-row-rank \(m\times n\) matrices with \(m_0\leq m\leq M\), \(n\geq m\), and \(a\leq\sigma_i(X)\leq b\)—and let \(\mathcal F\) be a family of evaluation schemes sharing an assignment over \(N_{\mathrm{st}}\) chronological stores (counting the initial Gram matrix of each block). Using the absolute worst-case error \(\mathcal E_{X,F}\) from \eqref{eq:worst}, define the normalized class worst-case error
\[
\mathcal E_{\mathcal X,\mathcal F}(\pi) := \sup_{F\in\mathcal F}\sup_{X\in\mathcal X}\frac{\mathcal E_{X,F}(\pi)}{\sqrt m}.
\]
When \(\mathcal X\) and \(\mathcal F\) are singletons, this reduces to the normalized error for a single input and evaluation order. For each input of order \(m\), a normalized tolerance \(\tau\) corresponds to the absolute tolerance \(\tau_{\mathrm{abs}}=\sqrt m\,\tau\) in Proposition~4.2. Writing \(k(\pi):=\sum_{t=0}^{N_{\mathrm{st}}-1}\pi_t\), we seek
\begin{equation}\label{eq:minimum}
k^\star := \min_{\pi\in\{0,1\}^{N_{\mathrm{st}}}}\bigl\{k(\pi):\mathcal E_{\mathcal X,\mathcal F}(\pi)\leq\tau\bigr\}.
\end{equation}
Combining the upper bounds of Sections~4.2--4.4 with feasible lower bounds such as Proposition~4.7 classifies each assignment into one of three outcomes:

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cc@{}}\toprule
Outcome & Criterion\\\midrule
Certified & Uniform upper bound at most \(\tau\) and all stores within range.\\
Excluded & A feasible sequence gives normalized error above \(\tau\) or causes overflow.\\
Undetermined & Bounds or range checks are inconclusive.\\
\bottomrule\end{tabular}\end{center}

Let \(\mathcal P:=\{0,1\}^{N_{\mathrm{st}}}\) denote the set of all assignments, and let \(\mathcal C_\tau\) and \(\mathcal R_\tau\) be the certified and excluded subsets, respectively. Define
\begin{equation}\label{eq:counts}
\begin{aligned}
k_{\mathrm{lower}} &:= \min_{\pi\in\mathcal P\setminus\mathcal R_\tau}k(\pi),\\
k_{\mathrm{upper}} &:= \min_{\pi\in\mathcal C_\tau}k(\pi),
\end{aligned}
\end{equation}
with the convention \(\min\varnothing:=+\infty\).

\textbf{Corollary 4.8 (Minimum number of higher-precision stores).} Under the normwise model \eqref{eq:model}, the minimum number of higher-precision stores required to meet \(\tau\) satisfies
\begin{equation}\label{eq:bracket}
k_{\mathrm{lower}} \leq k^\star \leq k_{\mathrm{upper}}.
\end{equation}
In particular, if \(k_{\mathrm{lower}}=k_{\mathrm{upper}}<\infty\), then \(k^\star\) is determined exactly and every certified assignment attaining \(k_{\mathrm{upper}}\) solves \eqref{eq:minimum}.

Corollary~4.8 also prunes the search for an optimal assignment: once a configuration with \(k\) higher-precision stores is certified, only assignments with fewer than \(k\) such stores need to be inspected to lower \(k_{\mathrm{upper}}\). Conversely, a perturbation sequence witnessing a violation remains feasible whenever the store budgets are relaxed (provided no store overflows), allowing a single witness to exclude multiple assignments simultaneously.

In general, a gap may remain between \(k_{\mathrm{lower}}\) and \(k_{\mathrm{upper}}\), governed on the upper side by how tightly we control the quadratic terms and their dependence on earlier errors, and on the lower side by the perturbation witnesses found. Section~5 evaluates the cost of joint optimization, the tightness of these bounds, optimal assignments for entire input classes, and their performance on GPUs.

\section{Numerical experiments}

We evaluate the framework across four questions: how fast the spectral weight exchange algorithm computes the joint first-order error (Section~5.1), how much tighter the finite error bounds are than local baselines (Section~5.2), whether a singular value interval and a matrix-size bound suffice to certify an optimal precision assignment for an entire input class (Section~5.3), and how the certified assignment compares with other placements of the same number of FP32 stores on GPUs (Section~5.4).

Throughout, we test four polynomial polar iterations from Du and Su~\cite{switch}: PS2-55, PS2-64, PS3-55, and PS3-64. Each scheme consists of two successive polynomial blocks; each block starts from \(G=XX^\top\), executes squares and linear combinations of the form \eqref{eq:evaluation}, and multiplies the final symmetric matrix on the right by \(X\). The prefixes PS2 and PS3 indicate two and three square matrix buffers, respectively, and the trailing digits give the number of squares in the two blocks (for example, PS3-64 uses six squares in the first block and four in the second). Each complete evaluation therefore performs ten squares and twelve symmetric matrix stores (including the initial Gram matrix of each block). Sections~5.1 and~5.2 study the first block on a CPU, while Sections~5.3 and~5.4 consider both blocks.

\subsection{Cost of computing the joint worst-case error}

We tested five solvers on \(72\) first-block problems with \(m=2^j\) (\(1\leq j\leq9\)) and two spectrum--precision combinations per scheme. Starting from the semidefinite program (SDP) of Juditsky et al.~\cite{jkn}, Appendix~A derives the block SDP \eqref{eq:sdp} by grouping entries by spectral coordinate and the equivalent second-order cone program (SOCP) \eqref{eq:socp} by taking Schur complements. We compared these three conic formulations with two methods that solve \eqref{eq:primal} directly: a multiplicative update that rescales each weight by its gradient component and renormalizes (Section~SM4.1), and Algorithm~1, which transfers weight between two coordinates at a time. All timings were recorded on a single thread on Apple Silicon using Python 3.12.14 and Clarabel 0.11.1~\cite{clarabel} for the conic programs.

Every returned solution was independently checked against \eqref{eq:primal} and \eqref{eq:dual} to require \((U-L)/U\leq 10^{-6}\). Across all \(72\) cases, the verified intervals produced by the methods tested in each case had a nonempty intersection, confirming numerical consistency. Both the SOCP and Algorithm~1 met the \(10^{-6}\) accuracy target on all \(72\) cases. By contrast, the original SDP and block SDP were practical only up to \(m=32\) and \(m=128\) (passing all cases within those ranges), while the multiplicative update missed the tolerance in \(12\) cases at the two largest orders (\(m=256\) and \(m=512\)).

Table~\ref{tab:E.1} reports solution times with spectral propagation coefficients precomputed. Exploiting the shared spectral structure reduces solution time by orders of magnitude: at \(m=32\), the median time falls from \(778.693\) ms for the original SDP to \(116.223\) ms for the block SDP, \(1.680\) ms for the SOCP, and \(0.067\) ms for Algorithm~1. At \(m=512\) (\(N=131{,}328\) spectral coordinates), Algorithm~1 remains at \(2.476\) ms compared with \(684.680\) ms for the SOCP.

\begin{table}[htbp]\centering\caption{Solution times in milliseconds with spectral propagation coefficients precomputed. For each order, we report the median over eight cases of the median of three runs per case. Dashes mark orders not run for the larger SDP formulations. Fractions in parentheses indicate the number of cases meeting the accuracy target when not all eight passed.}\label{tab:E.1}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccccccc@{}}\toprule
$m$ & $N$ & Original SDP & Block SDP & SOCP & Multiplicative & Exchange\\\midrule
2 & 3 & 0.434 & 0.365 & 0.124 & 0.041 & 0.018\\
4 & 10 & 1.520 & 1.087 & 0.148 & 0.215 & 0.037\\
8 & 36 & 8.333 & 4.688 & 0.216 & 0.133 & 0.028\\
16 & 136 & 68.409 & 23.657 & 0.475 & 0.276 & 0.043\\
32 & 528 & 778.693 & 116.223 & 1.680 & 0.837 & 0.067\\
64 & 2,080 & --- & 674.830 & 6.544 & 3.306 & 0.131\\
128 & 8,256 & --- & 3,008.340 & 31.598 & 31.667 & 0.247\\
256 & 32,896 & --- & --- & 148.251 & (3/8) & 0.715\\
512 & 131,328 & --- & --- & 684.680 & (1/8) & 2.476\\
\bottomrule\end{tabular}\end{table}

Table~\ref{tab:1} measures end-to-end cost—including coefficient construction—for the two solvers that passed all \(72\) cases on a single configuration (PS3-64, equally spaced eigenvalues, all stores in FP16). At \(m=512\), replacing the SOCP with Algorithm~1 cuts total runtime from \(746.15\) ms to \(111.80\) ms (\(6.67\times\) faster) and reduces peak memory by approximately \(48.7\%\). Of the \(111.80\) ms, \(93.97\) ms are spent constructing the propagation coefficients and \(17.82\) ms on solution and verification, up to rounding (consistent with the \(18.04\) ms recorded for this specific configuration in the precomputed-coefficient benchmark, where Table~\ref{tab:E.1} reports the median \(2.476\) ms over all eight configurations). Because the coefficients depend only on the spectrum and evaluation order, they can be reused across all candidate precision assignments.

\begin{table}[htbp]\centering\caption{End-to-end time and peak memory for computing the joint first-order error from a given Gram spectrum (PS3-64, equally spaced eigenvalues, all stores in FP16). Times are medians of three runs and include coefficient construction, solution, and verification. Memory is peak process resident set size. Ratio is SOCP time divided by exchange time.}\label{tab:1}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cccccc@{}}\toprule
$m$ & SOCP (ms) & Exchange (ms) & Ratio & SOCP (MiB) & Exchange (MiB)\\\midrule
32 & 5.90 & 4.21 & 1.40 & 77.63 & 76.69\\
64 & 13.90 & 8.21 & 1.69 & 80.84 & 77.25\\
128 & 49.88 & 18.91 & 2.64 & 90.69 & 81.52\\
256 & 182.27 & 51.85 & 3.52 & 135.19 & 95.08\\
512 & 746.15 & 111.80 & 6.67 & 316.95 & 162.67\\
\bottomrule\end{tabular}\end{table}

\subsection{Tightness of the finite error bounds}

We prescribe the normalized output tolerance
\begin{equation}\label{eq:tolerance}
\frac{\|\widehat Y-Y\|_{\mathrm F}}{\sqrt m} \leq 0.01.
\end{equation}
The binary64 polynomial coefficients are treated as exact real numbers; each square matrix may be stored independently in FP16 or FP32, while arithmetic between stores and the final right multiplication by \(X\) are exact.

We enumerate all \(15{,}360\) assignments across \(160\) first-block cases with \(m\in\{16,256,4096,16384\}\) and \(d\in\{2,4,16\}\) distinct eigenvalues (supplement, Section~SM4.2). To bracket \(k^\star\) via Corollary~4.8, all methods share the same exclusion set \(\mathcal R_\tau\) of \(11{,}145\) assignments ruled out by feasible rank-one witnesses from Proposition~4.7.

Table~\ref{tab:2} compares eight bounds on the same assignments. Ordinary norm propagation bounds the square and linear terms separately. When both terms use the same matrix \(B\), the local spectral bound combines their first-order effects in \(aB^2+bB\), replacing \(2|a|\,\|B\|_2+|b|\) by \(\max_i|2a\lambda_i(B)+b|\). The separate spectral bound combines signed contributions along all paths from each source before summing the individual worst cases. At each stage, the trace baseline takes the smaller of the separate bound and the bound obtained with weights \(\alpha_s\) that minimize the trace of the enclosing ellipsoid's shape matrix~\cite{dur}.

The aggregate certification results show the benefit of retaining cancellation and accounting for the interaction between error sources. Ordinary norm propagation certifies at least one assignment in only \(83\) of the \(160\) cases (leaving \(\sum k_{\mathrm{upper}}\) undefined), whereas all remaining methods cover all \(160\). Retaining cancellation within each quadratic step raises the number of certified assignments from \(569\) to \(843\), and tracking signed contributions along all paths from each source more than doubles this count to \(2{,}101\) while reducing \(\sum k_{\mathrm{upper}}\) from \(776\) to \(666\).

\begin{table}[htbp]\centering\caption{Certification capability and minimum FP32 store counts across 160 cases (15,360 assignments). Certified gives the number of certified assignments, $\sum k_{\mathrm{upper}}$ is the sum of the smallest certified FP32 counts over all 160 cases, and Known $k^\star$ counts cases where $k_{\mathrm{lower}}=k_{\mathrm{upper}}$. The dash indicates incomplete coverage (only 83 of 160 cases covered). All methods share the exclusion set $\mathcal R_\tau$ of 11,145 assignments from Proposition~4.7.}\label{tab:2}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cccc@{}}\toprule
Method & Certified & $\sum k_{\mathrm{upper}}$ & Known $k^\star$\\\midrule
Ordinary norm propagation & 569 & --- & 4\\
Local spectral bound & 843 & 776 & 4\\
Separate spectral bounds & 2,101 & 666 & 20\\
Minimum of trace and separate bounds & 2,164 & 661 & 23\\
Separate, joint at output & 2,221 & 647 & 32\\
Stepwise joint & 2,264 & 643 & 34\\
Separate, quadratic constraints at output & 2,378 & 637 & 37\\
Stepwise joint, quadratic constraints at output & \textbf{2,411} & \textbf{635} & \textbf{39}\\
\bottomrule\end{tabular}\end{table}

Solving the joint spectral problem adds further gains over separate propagation: output-only joint optimization raises the count to \(2{,}221\) certificates, and stepwise joint optimization reaches \(2{,}264\), lowering \(k_{\mathrm{upper}}\) by one store in \(23\) cases and determining \(k^\star\) exactly in \(34\) cases (compared with \(20\) for separate propagation and \(4\) for the local baselines).

The last two rows of Table~\ref{tab:2} retain the intermediate radii and impose additional quadratic constraints in the output optimization (Section~SM2.1), coupling each source \(F_t\) to the error entering the square via \(\|a_t\Delta_{i_t}^2\|_{\mathrm F}\leq |a_t|\|\Delta_{i_t}\|_{\mathrm F}^2\) whenever \(\|\Delta_{i_t}\|_{\mathrm F}<d_{i_t}\). Adding these constraints to stepwise joint propagation yields \(2{,}411\) certificates, lowers \(k_{\mathrm{upper}}\) by one in eight additional cases (\(31\) cases in total relative to separate propagation), and resolves \(88.3\%\) of all \(15{,}360\) assignments (\(2{,}411\) certified and \(11{,}145\) excluded, leaving \(1{,}804\) unresolved). Together with Proposition~4.7, this determines \(k^\star\) exactly in \(39\) of the \(160\) cases and brackets it within one store in another \(73\). As noted in the remark in Section~4.2, exact determinations become rarer at the largest matrix orders because the normalized quadratic budget can grow with \(\sqrt m\) (Section~SM4.2 reports the breakdown by order).

\subsection{Optimal precision assignments for an input class}

We now ask whether a single precision assignment can be selected and proved optimal for all four complete two-block schemes \(F_2(F_1(X))\) without knowing individual singular values or their distribution. We represent each of the \(2^{12}=4{,}096\) candidate assignments by a 12-bit string listing the twelve chronological stores from left to right (indexed from \(1\) to \(12\)), with \(1\) denoting FP32 and \(0\) denoting FP16. Positions~1--6 and~7--12 belong to the two blocks in PS2-55 and PS3-55, whereas positions~1--7 and~8--12 do so in PS2-64 and PS3-64.

For full-row-rank matrices with \(16\leq m\leq M\) and \(n\geq m\), we examine two singular value ranges under the normalized tolerance \eqref{eq:tolerance}: the full unit interval \((0,1]\) (that is, \(\|X\|_2\leq 1\)) and the narrower interval \([3/8,3/4]\). Upper bounds are computed using Theorem~4.4 and Corollary~4.5 within each block and \eqref{eq:blocks} between blocks, taking the largest bound across all four schemes; grid values, propagation factors, and final dual bounds are enclosed by outward rounding. Assignments are excluded by explicit feasible perturbations, as detailed in Appendix~D.

\subsubsection*{Singular value range and minimum count}
Table~\ref{tab:3} lists certified common assignments across the four schemes for each input class.

\begin{table}[htbp]\centering\caption{Common precision assignments for two complete blocks across all four schemes. The reported bound is the maximum normalized upper bound over the four schemes, rounded upward to six decimal places.}\label{tab:3}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccccc@{}}\toprule
Singular values & $M$ & Assignment & $k^\star$ & Bound\\\midrule
\((0,1]\) & 3,072 & \textrm{111111111101} & 11 & 0.007704\\
\((0,1]\) & 16,384 & \textrm{111111111101} & 11 & 0.008033\\
\([3/8,3/4]\) & 2,048 & \textrm{111110110000} & 7 & 0.008190\\
\([3/8,3/4]\) & 3,072 & \textrm{111110110000} & 7 & 0.009178\\
\([3/8,3/4]\) & 3,584 & \textrm{111110110000} & 7 & 0.009810\\
\([3/8,3/4]\) & 16,384 & \textrm{111111110000} & \(7\leq k^\star\leq8\) & 0.008704\\
\bottomrule\end{tabular}\end{table}

On the full range \((0,1]\), keeping every store except position \(11\) in FP32 certifies all four schemes up to \(M=16{,}384\). Conversely, nine single-source witnesses force FP32 at positions \(1\) through \(8\) and \(12\), while each pair among positions \(9\), \(10\), and \(11\) admits a tolerance violation if both are stored in FP16. At least two of those three positions must therefore use FP32, yielding \(k_{\mathrm{lower}}=9+2=11\) and hence \(k^\star=11\).

Restricting the singular values to \([3/8,3/4]\) sharply lowers the required number of higher-precision stores, allowing five stores to use FP16 without knowing the singular vectors or spectral distribution.

\textbf{Proposition 5.1 (An optimal assignment for four higher-order schemes).} Let \(2{,}048\leq M\leq 3{,}584\), and consider all full-row-rank \(m\times n\) matrices with \(16\leq m\leq M\), \(n\geq m\), and \(3/8\leq\sigma_i(X)\leq 3/4\). Under the normwise model \eqref{eq:model}, the minimum number of FP32 stores required to guarantee normalized error at most \(0.01\) simultaneously across PS2-55, PS2-64, PS3-55, and PS3-64 is seven. One optimal assignment is
\begin{equation}\label{eq:seven}
\pi^\star := (1,1,1,1,1,0,1,1,0,0,0,0).
\end{equation}

\textbf{Proof.} Six feasible single-source perturbations constructed via Proposition~4.7—each with matrix order \(m\leq 2{,}048\)—force FP32 at positions \(1\), \(2\), \(3\), \(4\), \(5\), and \(7\). To show that six FP32 stores do not suffice, take PS2-55 with \(m=2{,}048\) and \(X=\operatorname{diag}(143/256,185/256,\ldots,185/256)\). Whenever positions \(6\), \(8\), \(9\), and \(10\) all use FP16, adding \((-20,43,6,24)/1024\), respectively, to their \((1,1)\) entries (with all other perturbations set to zero) satisfies \eqref{eq:model} at every store, and exact rational replay through both nonlinear blocks yields a normalized error strictly above \(0.0101472\). Thus at least seven FP32 stores are necessary.

Conversely, at \(M=3{,}584\), Corollary~4.5 and \eqref{eq:blocks} certify a common normalized upper bound of \(0.009810<0.01\) for \eqref{eq:seven}. Every smaller class in the stated range inherits this upper bound while containing all seven lower-bound witnesses, so Corollary~4.8 establishes \(k^\star=7\). Appendix~D details the numerical verification. \hfill$\square$

At \(M=16{,}384\) on \([3/8,3/4]\), keeping the first eight stores in FP32 certifies a common bound of \(0.008704\), narrowing the minimum to \(7\leq k^\star\leq 8\).

\subsubsection*{Effect of joint optimization on precision selection}
To isolate the impact of joint spectral propagation on the selected precision count, fix the interval \([3/8,3/4]\) and \(M=3{,}072\). The seven witnesses in Proposition~5.1 exclude \(4{,}036\) of the \(4{,}096\) assignments; among the \(60\) surviving candidates, only four use seven FP32 stores. Table~\ref{tab:4} compares separate and joint bounds on these four candidates (together with the eight-store reference) using identical grids and the same rules for bounding quadratic remainders and propagating errors between blocks.

\begin{table}[htbp]\centering\caption{Maximum normalized upper bounds over all four schemes on the same grouped grid for $[3/8,3/4]$ and $M=3{,}072$, rounded upward. The final row provides an eight-store reference.}\label{tab:4}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cccc@{}}\toprule
Assignment & FP32 stores & Separate & Joint\\\midrule
\textrm{111110110000} & 7 & 0.010923 & \textbf{0.009961}\\
\textrm{111111100000} & 7 & 0.038810 & 0.035671\\
\textrm{111110101000} & 7 & 0.051435 & 0.045581\\
\textrm{111110100100} & 7 & 0.063710 & 0.056970\\
\textrm{111111110000} & 8 & \textbf{0.005362} & \textbf{0.004858}\\
\bottomrule\end{tabular}\end{table}

All four separate bounds exceed \(0.01\), so separate propagation certifies no fewer than eight FP32 stores, whereas joint propagation yields \(0.009961\) for \eqref{eq:seven} and attains the optimal count of seven. Removing coordinate grouping and refining the univariate grid tightens the separate and joint bounds for \eqref{eq:seven} to \(0.010922\) and \(0.009178\) (rounded upward), respectively, leaving the certification decisions unchanged; Table~\ref{tab:3} reports this refined bound at \(M=3{,}072\).

Across matrix limits, joint propagation certifies \eqref{eq:seven} at \(M=2{,}560\), \(M=3{,}072\), and \(M=3{,}584\) where separate propagation leaves it unresolved, while both certify it at \(M=2{,}048\). Accounting for a common worst-case output direction can thus reduce the certified precision requirement whenever separate bounds lie close to the tolerance.

\subsection{Evaluation of the certified assignment on GPUs}

Proposition~5.1 determines the minimum number of FP32 stores needed for a uniform guarantee. With this budget fixed, how accurately does the certified assignment \eqref{eq:seven} evaluate the four polynomials on individual matrices? We first compare it with every other assignment using seven FP32 stores. We then examine how the choice of store locations affects accuracy at larger orders, including the upper limit \(M=3{,}584\) in Proposition~5.1.

For each FP16-quantized input \(X\in\mathbb R^{m\times n}\), we evaluate the same polynomial in the same order in FP64 to obtain \(Y_{64}\) and report
\begin{equation}\label{eq:evaluation-error}
e_{\mathrm{eval}}:=\frac{\|\widehat Y-Y_{64}\|_{\mathrm F}}{\sqrt m}.
\end{equation}
We use FP64 arithmetic between the prescribed stores in \emph{storage replay} and the mixed-precision operations described in Section~SM5.1 in \emph{native evaluation}. The experiments ran on three NVIDIA GeForce RTX 4090 GPUs, one per node, using PyTorch 2.8.0 and CUDA 12.8. All evaluations of a given input ran on the same GPU. At each order we use square matrices and matrices with twice as many columns as rows with four singular value profiles. We verified that the singular values of every quantized input lie in \([3/8,3/4]\).

\subsubsection*{Comparison with all seven-store assignments}

For \(m\in\{256,512,1024\}\), we generated one input per shape and profile, giving \(24\) inputs. For each of the \(\binom{12}{7}=792\) assignments, we took the maximum of \eqref{eq:evaluation-error} over the \(24\) inputs and four schemes and ranked the assignments in ascending order of this maximum.

In native evaluation, \eqref{eq:seven} ranked \(30\)th, with a maximum error of \(0.000856\). Storing the first seven matrices in FP32 ranked \(35\)th, with a maximum error of \(0.000991\). The smallest observed maximum was \(0.000624\), attained by \textrm{111110000101}. In storage replay, the corresponding ranks of \eqref{eq:seven} and the first-seven assignment were \(29\) and \(35\), respectively. All \(792\) assignments met the tolerance on these inputs. The sample ranking measures the accuracy of different placements at a fixed budget, whereas Proposition~5.1 establishes the minimum budget over the entire input class.

\subsubsection*{Placement of the seventh FP32 store}

The certified and first-seven assignments differ only in whether position \(6\) or position \(8\) uses FP32. To compare them at larger orders, we generated two inputs per shape and profile for each \(m\in\{2048,3072,3584,4096\}\). The first three orders lie within the range of Proposition~5.1. The last tests the same assignment beyond the certified range.

\begin{table}[htbp]
\centering
\caption{Native evaluation with seven FP32 stores. Each row for a fixed order covers \(16\) inputs and four schemes. The two error columns give the maximum of \eqref{eq:evaluation-error} for each assignment. Wins counts pairs with smaller error under \eqref{eq:seven}. Reduction is the median of the paired relative reductions from the first-seven assignment.}
\label{tab:5}
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(m\) & First seven & Assignment \eqref{eq:seven} & Wins & Reduction\\
\midrule
2,048 & 0.0006802 & 0.0006991 & 44/64 & \(8.51\%\)\\
3,072 & 0.0009585 & 0.0007490 & 43/64 & \(3.70\%\)\\
3,584 & 0.0008471 & 0.0007946 & 46/64 & \(4.60\%\)\\
4,096 & 0.0011259 & 0.0011762 & 47/64 & \(6.39\%\)\\
\midrule
All & 0.0011259 & 0.0011762 & 180/256 & \(6.05\%\)\\
\bottomrule
\end{tabular}
\end{table}

Moving the FP32 store from position \(6\) to position \(8\) reduced the native error in \(180\) of \(256\) pairs, with a median relative reduction of \(6.05\%\) (Table~\ref{tab:5}). The maximum error decreased at orders \(3{,}072\) and \(3{,}584\) but increased at \(2{,}048\) and \(4{,}096\). At the certified limit \(m=3{,}584\), the maximum error in storage replay was \(0.000700\), compared with the uniform bound of \(0.009810\) in Table~\ref{tab:3}. Even all-FP16 storage met the tolerance on these sampled inputs. Section~SM5.2 reports the results for all seven assignments.

\section{Conclusion and discussion}
The accuracy of mixed-precision polynomial polar iterations depends on both the polynomial and how it is evaluated. Contributions from the same perturbation can cancel along different paths, while different perturbations may attain their largest gains in different directions. The shared spectral structure of the exact iterates captures both effects in a common framework. Even with the polynomial and multiplication count fixed, the reuse and storage precision of intermediate matrices can substantially affect accuracy.

Spectral information about the inputs can also determine the precision budget. Given just a singular value interval and an upper bound on matrix size, one can certify a common assignment for repeated evaluations and, in some cases, prove that it uses the fewest possible higher-precision stores. Precision selection can thus take place when designing the evaluation scheme, without a fresh analysis at each invocation.

An interesting next step is to combine precision selection with polynomial design. Schemes with similar approximation errors and identical multiplication counts can differ in error amplification and storage requirements. Combining approximation and evaluation errors in a common criterion could enable joint selection of coefficients, evaluation order and storage precision under fixed memory and arithmetic budgets.

% Confirm funding details with the author before submission.
\section*{Declaration of competing interest}
The author declares no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Data availability}
The article and its supplementary material contain the numerical results and the specifications of the test problems. Appendix~D describes the verification of the precision assignments. Sections~SM4 and~SM5 give the experimental procedures and additional results.
% Add the repository DOI for the underlying data and code after deposit,
% or explain applicable restrictions on sharing before submission.

\section*{\raggedright Declaration of generative AI and AI-assisted technologies in the \mbox{manuscript preparation process}}
The author used ChatGPT to assist with checking mathematical derivations, experimental analysis. The author takes full responsibility for the content of the publication.
% Once author review and verification are complete, replace the last sentence with:
% After using these tools, the author reviewed, verified, and edited the content
% as needed and takes full responsibility for the content of the publication.

\setlength{\bibsep}{2pt plus 0.5pt minus 0.5pt}
\bibliographystyle{elsarticle-num}
\bibliography{references}

@article{bb,
 author={{\AA}ke Bj{\"o}rck and C. Bowie},
 title={An iterative algorithm for computing the best estimate of an orthogonal matrix},
 journal={SIAM J. Numer. Anal.}, volume={8}, pages={358--364}, year={1971}, doi={10.1137/0708036}}

@article{nh,
 author={Yuji Nakatsukasa and Nicholas J. Higham},
 title={Backward stability of iterations for computing the polar decomposition},
 journal={SIAM J. Matrix Anal. Appl.}, volume={33}, pages={460--479}, year={2012}, doi={10.1137/110857544}}

@article{jan,
 author={Branislav Jans{\'i}k and Stinne H{\o}st and Poul J{\o}rgensen and Jeppe Olsen and Trygve Helgaker},
 title={Linear-scaling symmetric square-root decomposition of the overlap matrix},
 journal={J. Chem. Phys.}, volume={126}, pages={124104}, year={2007}, doi={10.1063/1.2709881}}

@article{gl,
 author={Evan S. Gawlik and Melvin Leok},
 title={Iterative computation of the {Fr{\'e}chet} derivative of the polar decomposition},
 journal={SIAM J. Matrix Anal. Appl.}, volume={38}, pages={1354--1379}, year={2017}, doi={10.1137/16M108971X}}

@article{ah,
 author={Awad H. Al-Mohy and Nicholas J. Higham},
 title={Computing the {Fr{\'e}chet} derivative of the matrix exponential, with an application to condition number estimation},
 journal={SIAM J. Matrix Anal. Appl.}, volume={30}, pages={1639--1657}, year={2009}, doi={10.1137/080716426}}

@article{ps,
 author={M. S. Paterson and L. J. Stockmeyer},
 title={On the number of nonscalar multiplications necessary to evaluate polynomials},
 journal={SIAM J. Comput.}, volume={2}, pages={60--66}, year={1973}, doi={10.1137/0202007}}

@article{jar,
 author={Elias Jarlebring and Massimiliano Fasi and Emil Ringh},
 title={Computational graphs for matrix functions},
 journal={ACM Trans. Math. Softw.}, volume={48}, number={4}, pages={39:1--39:35}, year={2022}, doi={10.1145/3568991}}

@article{log,
 author={Elias Jarlebring and Jorge Sastre and Ib{\'a}{\~n}ez Gonz{\'a}lez, J. Javier},
 title={Polynomial approximations for the matrix logarithm with computation graphs},
 journal={Linear Algebra Appl.}, volume={721}, pages={692--714}, year={2025}, doi={10.1016/j.laa.2024.10.024}}

@article{liu,
 author={Xiaobo Liu},
 title={Mixed-precision {Paterson--Stockmeyer} method for evaluating polynomials of matrices},
 journal={SIAM J. Matrix Anal. Appl.}, volume={46}, number={1}, pages={811--835}, year={2025}, doi={10.1137/24M1675734}}

@misc{muon,
 author={Jingyuan Liu and Jianlin Su and Xingcheng Yao and others},
 title={{Muon} is scalable for {LLM} training},
 howpublished={arXiv:2502.16982}, year={2025}}

@misc{pe,
 author={Noah Amsel and David Persson and Christopher Musco and Robert M. Gower},
 title={The {Polar Express}: Optimal matrix sign methods and their application to the {Muon} algorithm},
 howpublished={International Conference on Learning Representations}, year={2026}}

@misc{gns,
 author={Noah Amsel and Jack Zhang and Kwangjun Ahn and Ali Naeimi and Austin Feng and Berlin Chen and Tri Dao and John Langford},
 title={{Dion3}: Full-stack orthogonal updates}, howpublished={arXiv:2608.11612}, year={2026}}

@misc{switch,
 author={Zhehang Du and Weijie Su},
 title={{Polar Switch}: Fast {Muon} orthogonalization with polynomial circuits},
 howpublished={arXiv:2610.26742}, year={2026}}

@article{thomas,
 author={Stephen Thomas}, title={Prepared momentum and polynomial {Gram} transforms},
 journal={Mathematics}, volume={14}, number={24}, pages={4637}, year={2026}, doi={10.3390/math14244637}}

@article{dur,
 author={C{\'e}cile Durieu and {\'E}ric Walter and Boris T. Polyak},
 title={Multi-input multi-output ellipsoidal state bounding},
 journal={J. Optim. Theory Appl.}, volume={111}, pages={273--303}, year={2001}, doi={10.1023/A:1011978200643}}

@article{jkn,
 author={Anatoli Juditsky and Georgios Kotsalis and Arkadi Nemirovski},
 title={Tight computationally efficient approximation of matrix norms with applications},
 journal={Open J. Math. Optim.}, volume={3}, pages={7}, year={2022}, doi={10.5802/ojmo.19}}

@misc{sag,
 author={Guillaume Sagnol},
 title={Approximation of a maximum-submodular-coverage problem involving spectral functions, with application to experimental design},
 howpublished={arXiv:1007.4152v2}, year={2011}}

@inproceedings{fw,
 author={Simon Lacoste-Julien and Martin Jaggi},
 title={On the global linear convergence of {Frank--Wolfe} optimization variants},
 booktitle={Advances in Neural Information Processing Systems}, volume={28}, pages={2492--2500}, year={2015}}

@article{sion,author={Maurice Sion},title={On general minimax theorems},journal={Pacific J. Math.},year={1958},volume={8},pages={171--176},doi={10.2140/pjm.1958.8.171}}

@book{rock,author={R. Tyrrell Rockafellar},title={Convex Analysis},publisher={Princeton University Press},year={1970}}

@misc{ieee,author={{IEEE}},title={{IEEE} Standard for Floating-Point Arithmetic},howpublished={IEEE Std 754-2019},year={2019},doi={10.1109/IEEESTD.2019.8766229}}

@misc{clarabel,author={Paul J. Goulart and Yuwen Chen},title={{Clarabel}: An interior-point solver for conic programs with quadratic objectives},howpublished={arXiv:2405.12762},year={2024}}

@techreport{kraft,author={Dieter Kraft},title={A software package for sequential quadratic programming},institution={Institut f{\"u}r Dynamik der Flugsysteme},number={DFVLR-FB 88-28},year={1988}}

@book{higham,author={Nicholas J. Higham},title={Functions of Matrices: Theory and Computation},publisher={SIAM},address={Philadelphia},year={2008},doi={10.1137/1.9780898717778}}

@article{pvgrid,
 author={Federico Piazzon and Marco Vianello},
 title={A note on total degree polynomial optimization by {Chebyshev} grids},
 journal={Optim. Lett.}, volume={12}, pages={63--71}, year={2018},
 doi={10.1007/s11590-017-1166-1}}

\appendix
\renewcommand{\theequation}{\Alph{section}.\arabic{equation}}
\renewcommand{\theHequation}{app.\Alph{section}.\arabic{equation}}
\renewcommand{\thetable}{\Alph{section}.\arabic{table}}

\section{Proofs for spectral propagation and joint optimization}

\textbf{Proof of Proposition 3.1.}
Let \(D_t\) denote the derivative of the perturbed \(B_t\) with respect to \(\theta\) at zero, so that \(D_t=0\) for \(t<s\) and \(D_s=E_s\). For a matrix square,
\[
\left.\frac{\mathrm d}{\mathrm d\theta}(B+\theta D)^2\right|_{\theta=0}
=BD+DB.
\]
When \(B=\beta(G)\), transforming to the eigenbasis of \(G\) yields
\(P^\top(BD+DB)P=\beta(\Lambda)(P^\top DP)+(P^\top DP)\beta(\Lambda)\),
whose \((i,j)\) entry is
\(\bigl[\beta(\lambda_i)+\beta(\lambda_j)\bigr](P^\top DP)_{ij}\).
Linear combinations propagate derivatives with their original coefficients. Differentiating \eqref{eq:evaluation} for \(t>s\) therefore gives
\[
D_t=a_t(B_{i_t}D_{i_t}+D_{i_t}B_{i_t})
+\sum_{r<t}b_{tr}D_r.
\]
Induction via \eqref{eq:recurrence} yields
\((P^\top D_tP)_{ij}=h_{t,s}(\lambda_i,\lambda_j)(\widetilde E_s)_{ij}\).
Setting \(t=S\) and multiplying on the right by the fixed matrix \(X\) gives \eqref{eq:source}. \hfill$\square$

\textbf{Proof of Corollary 3.2.}
Let \(e_q\) denote the coordinates of \(P^\top EP\) in the orthonormal basis of Section~3.2. By \eqref{eq:source} and \eqref{eq:gram-gains},
\[
\|\mathcal L_s(E)\|_{\mathrm F}^2
=\sum_q k_{sq}^2e_q^2
\leq\left(\max_q k_{sq}^2\right)\|E\|_{\mathrm F}^2.
\]
A unit perturbation supported on a coordinate attaining \(\max_q|k_{sq}|\) achieves equality. \hfill$\square$

\textbf{Proof of Theorem 3.3.}
Let \(e_s\) be the coordinate vector of \(P^\top E_sP\) in the basis of Section~3.2 and set \(K_s:=\operatorname{diag}(k_{s1},\ldots,k_{sN})\). Because \(\sum_{s\in\mathcal I}\mathcal L_s(E_s)=P\bigl(\sum_{s\in\mathcal I}M_s\bigr)P^\top X\) and \(M:=\sum_{s\in\mathcal I}M_s\) is symmetric, applying \eqref{eq:gram-gains} to \(M\) together with \eqref{eq:source} gives
\[
\left\|\sum_{s\in\mathcal I}\mathcal L_s(E_s)\right\|_{\mathrm F}^2
=\sum_{q=1}^{N}
\left(\sum_{s\in\mathcal I}k_{sq}(e_s)_q\right)^2,
\]
and hence
\[
\Gamma(\varepsilon)
=\max_{\|e_s\|_2\leq\varepsilon_s}
\left\|\sum_{s\in\mathcal I}K_se_s\right\|_2.
\]
By duality of the Euclidean norm,
\[
\begin{aligned}
\Gamma(\varepsilon)
&=\max_{\|z\|_2=1}
\max_{\|e_s\|_2\leq\varepsilon_s}
\sum_{s\in\mathcal I}z^\top K_se_s\\
&=\max_{\|z\|_2=1}
\sum_{s\in\mathcal I}\varepsilon_s\|K_sz\|_2\\
&=\max_{\|z\|_2=1}
\sum_{s\in\mathcal I}\varepsilon_s
\sqrt{\sum_{q=1}^{N}k_{sq}^2z_q^2},
\end{aligned}
\]
where the second equality follows because for fixed \(z\) each \(e_s\) independently maximizes \(z^\top K_se_s\). Setting \(w_q:=z_q^2\), we see that as \(z\) ranges over the unit sphere, \(w\) ranges over the simplex \(\Delta_N\), which proves \eqref{eq:primal}.

To prove \eqref{eq:dual}, set \(b_s:=\varepsilon_s\sqrt{\sum_q k_{sq}^2w_q}\). Weighted Cauchy--Schwarz gives
\[
\left(\sum_s b_s\right)^2
=\inf_{\alpha\in\Delta_r^\circ}\sum_s\frac{b_s^2}{\alpha_s},
\]
with weights proportional to \(b_s\), or to \(b_s+\eta\) as \(\eta\downarrow0\) if some entries vanish. The objective on the right is linear in \(w\) and convex in \(\alpha\). Since \(\Delta_N\) is compact, Sion's minimax theorem~\cite{sion} allows us to interchange the maximum and infimum. Maximizing over the vertices of \(\Delta_N\) gives \eqref{eq:dual}. \hfill$\square$

\textbf{Exactness of the semidefinite relaxation.}
Equation \eqref{eq:joint} can also be viewed as an induced norm from a product of Euclidean balls to a Euclidean space. To see why the semidefinite relaxation of Juditsky et al.~\cite{jkn} is exact here, absorb the budgets into the propagation operators and write
\[
\mathcal K:=
\begin{bmatrix}
\varepsilon_{s_1}K_{s_1}&\cdots&\varepsilon_{s_r}K_{s_r}
\end{bmatrix},
\]
where \(\mathcal I=\{s_1,\ldots,s_r\}\). The relaxation minimizes \(\mu+\sum_s\xi_s\) subject to
\[
\begin{pmatrix}
\mu I_N&\mathcal K/2\\
\mathcal K^\top/2&\operatorname{diag}(\xi)\otimes I_N
\end{pmatrix}
\succeq0.
\]
Set \(C_{sq}:=\varepsilon_s k_{sq}\), so that \(A_{sq}=C_{sq}^2\), and let \(c_q\) denote column \(q\) of \(C\). Since every \(K_s\) is diagonal, simultaneously permuting rows and columns by spectral coordinate decomposes this matrix into \(N\) diagonal blocks sharing \(\mu\) and \(\xi\). The resulting program is
\begin{equation}\label{eq:sdp}
\begin{aligned}
\underset{\mu,\xi}{\operatorname{minimize}}\quad
&\mu+\sum_{s\in\mathcal I}\xi_s\\
\operatorname{subject\ to}\quad&
\begin{pmatrix}
\mu&c_q^\top/2\\
c_q/2&\operatorname{diag}(\xi)
\end{pmatrix}
\succeq0,\qquad q=1,\ldots,N.
\end{aligned}
\end{equation}

Since every retained row of \(C\) is nonzero, the semidefinite constraints force \(\xi_s>0\). Taking Schur complements expresses the optimal value of \eqref{eq:sdp} as
\[
\inf_{\xi_s>0}
\left\{\sum_s\xi_s+\frac14\max_q\sum_s\frac{A_{sq}}{\xi_s}\right\}.
\]
Writing \(t:=\sum_s\xi_s\) and \(\alpha_s:=\xi_s/t\), this becomes
\[
\inf_{\alpha\in\Delta_r^\circ}\inf_{t>0}
\left\{t+\frac1{4t}\max_q\sum_s\frac{A_{sq}}{\alpha_s}\right\}.
\]
Using \(\inf_{t>0}\bigl(t+a/(4t)\bigr)=\sqrt a\) for \(a>0\) and invoking \eqref{eq:dual} gives
\[
\inf_{\alpha\in\Delta_r^\circ}
\sqrt{\max_q\sum_s\frac{A_{sq}}{\alpha_s}}
=\Gamma(\varepsilon).
\]

Common spectral coordinates thus make the general relaxation exact and reduce a single semidefinite constraint of order \((r+1)N\) to \(N\) constraints of order \(r+1\). Introducing auxiliary variables \(y_s\), we can further rewrite \eqref{eq:sdp} as
\begin{equation}\label{eq:socp}
\begin{aligned}
\underset{\mu,\xi,y}{\operatorname{minimize}}\quad
&\mu+\sum_s\xi_s\\
\operatorname{subject\ to}\quad
&\mu\geq\sum_s A_{sq}y_s,\qquad q=1,\ldots,N,\\
&\xi_sy_s\geq\frac14,\qquad \xi_s,y_s\geq0.
\end{aligned}
\end{equation}
For fixed \(\xi_s>0\), the smallest admissible \(y_s=1/(4\xi_s)\) recovers the Schur complement bound. Each product constraint in \eqref{eq:socp} is representable as a rotated second-order cone, yielding an equivalent program with \(r\) three-dimensional rotated cones and \(N\) linear inequalities.

\textbf{Proof of Corollary 3.4.}
For every \(w\in\Delta_N\),
\[
\sqrt{\sum_q k_{sq}^2w_q}
\leq\max_q|k_{sq}|=\kappa_s,
\]
with equality if and only if the support of \(w\) is contained in \(\mathcal Q_s\). Since all retained budgets are positive, attaining the separate bound requires equality in every term of \eqref{eq:primal}, and such a \(w\) exists precisely when \eqref{eq:equality} holds. \hfill$\square$

\textbf{Proof of Proposition 3.5.}
For \(w\in\Delta_N\), the vector \(y:=Aw=\sum_q w_qa_q\) lies in the convex hull \(\mathcal C:=\operatorname{conv}\{a_1,\ldots,a_N\}\), so \eqref{eq:simplex} is equivalent to
\[
\max_{y\in\mathcal C}\phi(y),
\qquad
\phi(y):=\sum_{s=1}^{r}\sqrt{y_s}.
\]
Let \(y^\star\) be an optimizer. Since zero rows of \(A\) have been omitted, the mean \(\bar y\) of all columns is strictly positive. If \(y^\star\) had a zero entry, then for small \(\delta>0\) the point \(y_\delta:=(1-\delta)y^\star+\delta\bar y\) would increase the objective by a positive multiple of \(\sqrt\delta\) from the zero entries while changing the positive entries by \(O(\delta)\), giving \(\phi(y_\delta)>\phi(y^\star)\) for sufficiently small \(\delta\) and contradicting optimality. Hence \(y^\star>0\).

By first-order optimality, \(\nabla\phi(y^\star)^\top(y-y^\star)\leq0\) for all \(y\in\mathcal C\), so \(y^\star\) lies on the supporting hyperplane with nonzero normal \(\nabla\phi(y^\star)\). The intersection of this hyperplane with \(\mathcal C\) has affine dimension at most \(r-1\). Every column appearing with positive weight in a convex representation of \(y^\star\) must lie on this hyperplane. By Carath\'eodory's theorem~\cite{rock}, \(y^\star\) can therefore be written as a convex combination of at most \(r\) columns \(a_q\), whose coefficients yield an optimizer satisfying \eqref{eq:sparsity}. \hfill$\square$

\textbf{Proof of Proposition 3.6.}
Differentiation gives
\begin{equation}\label{eq:gradient}
g_q=\partial_qF(w)=\frac12\sum_s\frac{A_{sq}}{\ell_s(w)}.
\end{equation}
Substituting the weights \eqref{eq:weights} into \eqref{eq:upper} gives \eqref{eq:gradient-bound}. Since \(w^\top g=\frac12\sum_s(Aw)_s/\ell_s(w)=F(w)/2\), \eqref{eq:gap} follows. At optimality, \(\max_qg_q=w^\top g\). \hfill$\square$

\textbf{Line search.}
For \(Aw>0\), the line objective in \eqref{eq:line-search} has derivatives in the interior of the feasible interval given by
\[
\psi'(\gamma)
=\frac12\sum_s\frac{d_s}{\sqrt{v_s+\gamma d_s}},
\qquad
\psi''(\gamma)
=-\frac14\sum_s\frac{d_s^2}{(v_s+\gamma d_s)^{3/2}}
\leq0.
\]
For an ascent direction, if the left derivative at \(w_{q^-}\) is nonnegative, we take \(\gamma=w_{q^-}\). Otherwise we solve \(\psi'(\gamma)=0\) in the interior using a safeguarded Newton method that falls back to bisection whenever a Newton step leaves the current bracket.

\textbf{Proof of Proposition 3.7.}
Write \(y^{(k)}:=Aw^{(k)}\) and \(\phi(y):=\sum_{s=1}^{r}\sqrt{y_s}\), so that \(F(w^{(k)})=\phi(y^{(k)})\). Recall that \(a_q\) denotes column \(q\) of \(A\), and set \(\mathcal C:=\operatorname{conv}\{a_1,\ldots,a_N\}\).

First, every component of \(y^{(k)}\) remains strictly positive. Suppose \(y^{(k)}>0\). If any component vanished at the right endpoint of the exchange segment, the corresponding square root would have left derivative \(-\infty\) there, so that endpoint could not maximize the line objective. By induction, \(y^{(k)}>0\) holds for all \(k\geq0\).

Because zero step length is feasible in the exact line search, \(F(w^{(k+1)})\geq F(w^{(k)})\). By compactness of \(\mathcal C\) and continuity of \(\phi\), the objective values converge to a finite limit. In particular,
\begin{equation}\label{eq:increments}
\phi(y^{(k+1)})-\phi(y^{(k)})\longrightarrow0.
\end{equation}
We next show that
\begin{equation}\label{eq:convergence}
\|y^{(k+1)}-y^{(k)}\|_2\longrightarrow0.
\end{equation}
By optimality of the line search,
\(\phi\bigl((y^{(k)}+y^{(k+1)})/2\bigr)\leq\phi(y^{(k+1)})\).
If \eqref{eq:convergence} failed, compactness would yield a subsequence with \(y^{(k_j)}\to y\) and \(y^{(k_j+1)}\to\widehat y\) for some \(y\ne\widehat y\). By \eqref{eq:increments} and continuity, \(\phi(y)=\phi(\widehat y)\), whereas strict concavity of \(\phi\) gives
\[
\phi\left(\frac{y+\widehat y}{2}\right)
>\frac{\phi(y)+\phi(\widehat y)}{2}
=\phi(\widehat y),
\]
contradicting optimality of the line search. Thus \eqref{eq:convergence} holds.

Let \(\bar y\) be any accumulation point of \(\{y^{(k)}\}\), and define
\[
g_q(y):=\frac12\sum_s\frac{A_{sq}}{\sqrt{y_s}},
\]
interpreting the summand at \(y_s=0\) as \(+\infty\) if \(A_{sq}>0\) and as \(0\) if \(A_{sq}=0\). For any \(y=Aw>0\), equation \eqref{eq:gradient} gives
\begin{equation}\label{eq:weighted-gradient}
g_q(y)=\frac{\partial F(w)}{\partial w_q},
\qquad
\sum_q w_qg_q(y)=\frac{\phi(y)}{2}.
\end{equation}
Set \(c:=\phi(\bar y)/2\) and \(\mathcal H:=\{q:g_q(\bar y)>c\}\). Suppose for contradiction that \(\bar y\) is suboptimal. If \(\bar y>0\), the first-order optimality condition for concave maximization fails, so \(\max_qg_q(\bar y)>\phi(\bar y)/2\) and \(\mathcal H\) is nonempty. If \(\bar y\) has a zero component, the absence of zero rows in \(A\) ensures that \(g_q(\bar y)=+\infty\) for some \(q\), so \(\mathcal H\) is again nonempty.

Choose a subsequence with \(y^{(k_j)}\to\bar y\). The complement of \(\mathcal H\) is nonempty, since otherwise all \(g_q(y^{(k_j)})\) would eventually exceed their weighted average \(\phi(y^{(k_j)})/2\) in \eqref{eq:weighted-gradient}. By \eqref{eq:convergence}, \(y^{(k_j+\ell)}\to\bar y\) for every fixed nonnegative integer \(\ell\). For \(q\notin\mathcal H\), we have \(A_{sq}=0\) whenever \(\bar y_s=0\), so \(g_q\) remains finite and continuous at \(\bar y\). Since there are finitely many coordinates, and at \(\bar y\) the gradients in \(\mathcal H\) lie strictly above \(c\) while all others are at most \(c\), we have for all sufficiently large \(j\) and all \(\ell=0,\ldots,N\),
\begin{equation}\label{eq:separation}
\min_{q\in\mathcal H}g_q(y^{(k_j+\ell)})
>
\max_{q\notin\mathcal H}g_q(y^{(k_j+\ell)}),
\end{equation}
and
\begin{equation}\label{eq:support}
\min_{q\in\mathcal H}g_q(y^{(k_j+\ell)})
>
\frac{\phi(y^{(k_j+\ell)})}{2}.
\end{equation}

At every iterate, \eqref{eq:weighted-gradient} gives
\(\min_{q:w_q>0}g_q(y)\leq\sum_q w_qg_q(y)=\phi(y)/2\).
Combining this with \eqref{eq:separation} and \eqref{eq:support}, each of the \(N\) consecutive steps \(k\in\{k_j,\ldots,k_j+N-1\}\) selects \(q^+\in\mathcal H\) and \(q^-\notin\mathcal H\). By \eqref{eq:separation} applied at step \(k+1\), we still have \(g_{q^+}(y^{(k+1)})>g_{q^-}(y^{(k+1)})\). An interior line maximizer would require a zero directional derivative at the new point, namely
\(\psi'(\gamma)=g_{q^+}(y^{(k+1)})-g_{q^-}(y^{(k+1)})=0\),
a contradiction. A zero step is also excluded because the initial directional derivative is strictly positive. Every step \(k\in\{k_j,\ldots,k_j+N-1\}\) must therefore take the full feasible length \(\gamma=w_{q^-}^{(k)}\), removing one coordinate outside \(\mathcal H\) from the support while adding weight only within \(\mathcal H\). Because \(\mathcal H\) is nonempty, its complement contains at most \(N-1\) coordinates, making \(N\) consecutive such steps impossible. Hence every accumulation point \(\bar y\) is optimal.

By strict concavity of \(\phi\), the optimizer \(y^\star\) is unique, so \(Aw^{(k)}\to y^\star\). The proof of Proposition~3.5 shows that \(y^\star>0\), and therefore
\(\lim_{k\to\infty}F(w^{(k)})=\phi(y^\star)=\Gamma(\varepsilon)\).
Continuity of the gradient at \(y^\star\) and first-order optimality then yield \(\max_qg_q(y^{(k)})-\phi(y^{(k)})/2\to0\). Finally, Proposition~3.6 gives
\[
U(w^{(k)})^2-L(w^{(k)})^2
=2\phi(y^{(k)})
\left(\max_qg_q(y^{(k)})-\frac{\phi(y^{(k)})}{2}\right)
\longrightarrow0.
\]
Since \(0\leq L(w^{(k)})\leq U(w^{(k)})\), it follows that
\(\lim_{k\to\infty}\bigl[U(w^{(k)})-L(w^{(k)})\bigr]=0\).
As \(\Gamma(\varepsilon)>0\), the relative gap in \eqref{eq:stopping} also tends to zero. \hfill$\square$

\section{Proofs for finite error bounds and precision selection}

\textbf{Proof of Theorem 4.1.}
For fixed \(F_0,\ldots,F_S\), equation \eqref{eq:finite-recurrence}, together with \(\Delta_0=F_0\), is the linear recurrence of Proposition~3.1 with an additive perturbation \(F_t\) injected at each store. Induction on \(t\) in the eigenbasis \(P\), using \eqref{eq:recurrence} along with the conventions \(h_{r,s}=0\) for \(r<s\) and \(h_{t,t}=1\), yields
\[
(P^\top\Delta_tP)_{ij}
=\sum_{s=0}^{t}h_{t,s}(\lambda_i,\lambda_j)(P^\top F_sP)_{ij}.
\]
Setting \(t=S\) and using \(\widehat Y-Y=\Delta_SX\) gives \eqref{eq:decomposition} by Proposition~3.1.

For \(t=0\), we have \(\|F_0\|_{\mathrm F}=\|E_0\|_{\mathrm F}\leq\varepsilon_0=v_0\). For \(1\leq t\leq S\), letting \(\|\cdot\|_2\) denote the spectral norm, we have
\[
\|a_t\Delta_{i_t}^{\,2}\|_{\mathrm F}
\leq |a_t|\,\|\Delta_{i_t}\|_2\|\Delta_{i_t}\|_{\mathrm F}
\leq |a_t|\,\|\Delta_{i_t}\|_{\mathrm F}^2
\leq |a_t|d_{i_t}^{\,2}=q_t,
\]
and hence \(\|F_t\|_{\mathrm F}\leq q_t+\varepsilon_t=v_t\). Because every realized \(F_s\) is symmetric and satisfies the norm constraint in \eqref{eq:joint}, applying \eqref{eq:joint} to \eqref{eq:decomposition} establishes \eqref{eq:finite-bound}. \hfill$\square$

\textbf{Proof of Proposition 4.2.}
At \(t=0\), we have \(Z_0=B_0=G\) and \(\Delta_0=F_0=E_0\). Since \(V_0=\|G\|_{\mathrm F}\leq\Omega_0\), the initial store does not overflow. Equations \eqref{eq:model} and \eqref{eq:rounding} then give
\(\|E_0\|_{\mathrm F}\leq\varepsilon_0=d_0=v_0\).

Suppose the bounds hold for all indices strictly less than \(t\). By \eqref{eq:finite-recurrence}, writing \(Z_t-B_t\) in the eigenbasis \(P\) separates the linear contribution of \(F_0,\ldots,F_{t-1}\), whose Frobenius norm is at most \(\Gamma_t(v_0,\ldots,v_{t-1})\), from the quadratic term \(a_t\Delta_{i_t}^{\,2}\), whose Frobenius norm is at most
\(|a_t|\,\|\Delta_{i_t}\|_2\|\Delta_{i_t}\|_{\mathrm F}\leq|a_t|d_{i_t}^{\,2}=q_t\).
The triangle inequality therefore yields
\(\|Z_t-B_t\|_{\mathrm F}\leq\Gamma_t(v_0,\ldots,v_{t-1})+q_t=r_t\).
Since
\[
\max_{i,j}|(Z_t)_{ij}|
\leq\|Z_t\|_{\mathrm F}
\leq V_t+r_t
\leq\Omega_t,
\]
store \(t\) does not overflow. By \eqref{eq:model} and \eqref{eq:rounding},
\[
\|E_t\|_{\mathrm F}
\leq u_t\|Z_t\|_{\mathrm F}+m\nu_t
\leq u_t(V_t+r_t)+m\nu_t
=\varepsilon_t.
\]
Consequently, \(\|\Delta_t\|_{\mathrm F}\leq r_t+\varepsilon_t=d_t\) and \(\|F_t\|_{\mathrm F}\leq q_t+\varepsilon_t=v_t\). Induction and Theorem~4.1 yield the output guarantee under \eqref{eq:certificate}. \hfill$\square$

\textbf{Proof of Corollary 4.3.}
Separate propagation and output-only joint optimization share the same intermediate recurrence and hence produce the same budgets \(v_0,\ldots,v_S\). The inequality \(\Gamma(v_0,\ldots,v_S)\leq\Sigma(v_0,\ldots,v_S)\) then gives \(\mathcal B_{\mathrm{out}}\leq\mathcal B_{\mathrm{sep}}\). Moreover, both \(\Gamma_t\) and \(\Sigma_t\) are nondecreasing in each nonnegative budget. Since \(\Gamma_t\leq\Sigma_t\) and all remaining operations in \eqref{eq:radii} preserve ordering on nonnegative arguments, induction shows that each \(d_t\) and \(v_t\) from stepwise joint optimization is at most its counterpart from separate propagation. Monotonicity of \(\Gamma\) at the output then yields \(\mathcal B_{\mathrm{step}}\leq\mathcal B_{\mathrm{out}}\). \hfill$\square$

\textbf{Proof of Theorem 4.4.}
If \(r=0\), all three quantities in \eqref{eq:mesh-factor} vanish. Assume \(r>0\). The lower bound holds because every grid pair lies in \(I^2\). Conversely, for any fixed \(\alpha\in\Delta_r^\circ\), the polynomial \(P_\alpha:=\sum_{s\in\mathcal I}\mathcal A_s/\alpha_s\) is nonnegative on \(I^2\) and has total degree at most \(p_{\!A}\). Lemma~C.1 bounds its maximum on \(I^2\) by \(\sec^2\bigl(\pi p_{\!A}/(4J)\bigr)\) times its maximum on the grid. Taking the infimum over \(\alpha\) and the square root establishes \eqref{eq:mesh-factor}. Finally, as in Proposition~3.5, the optimizing convex combination uses at most \(r\) pairs and hence at most \(2r\) eigenvalues. Appendices~C.1 and~C.2 provide the full details. \hfill$\square$

\textbf{Proof of Corollary 4.5.}
Fix an input in the class. By positive homogeneity and monotonicity of \(\Gamma_t\),
\[
\frac{\Gamma_t(v_0,\ldots,v_{t-1})}{\sqrt m}
=\Gamma_t\!\left(\frac{v_0}{\sqrt m},\ldots,\frac{v_{t-1}}{\sqrt m}\right)
\leq\overline\Gamma_{t,I}(\bar v_0,\ldots,\bar v_{t-1})
\]
whenever \(v_s/\sqrt m\leq\bar v_s\) for all \(s<t\). In particular, the normalized quadratic remainder satisfies
\[
\frac{q_t}{\sqrt m}
=|a_t|\sqrt m
\left(\frac{d_{i_t}}{\sqrt m}\right)^2
\leq |a_t|h\bar d_{i_t}^{\,2}
=\bar q_t.
\]
Since \(\sqrt m\leq h\) and \(V_t/\sqrt m\leq\overline V_t\), induction in \eqref{eq:radii} bounds each of \(q_t,r_t,\varepsilon_t,d_t,v_t\) divided by \(\sqrt m\) by its barred counterpart. The overflow condition follows from \(V_t+r_t\leq h(\overline V_t+\bar r_t)\). Applying the same argument to \(\Gamma\) establishes the output bound. \hfill$\square$

\textbf{Proof of Proposition 4.6.}
The nonzero eigenvalues of the symmetric embedding
\(\mathcal S(X):=\left(\begin{smallmatrix}0&X\\X^\top&0\end{smallmatrix}\right)\)
are the signed nonzero singular values \(\pm\sigma_i(X)\). Since \(f\) is an odd polynomial, \(f(\mathcal S(X))=\mathcal S(F(X))\). For eigenvalues of the same sign, the mean value theorem bounds the divided difference of \(f\) by \(\max_{[a,b]}|f'|\). For opposite-sign pairs \(s,-t\) with \(s,t>0\),
\[
\frac{f(s)-f(-t)}{s+t}
=\frac{s}{s+t}p(s^2)+\frac{t}{s+t}p(t^2),
\]
whose magnitude is at most \(\max_{s\in[a,b]}|p(s^2)|\), as is the divided difference between a nonzero eigenvalue and zero. Applying these bounds entrywise in the eigenbases of \(\mathcal S(X_1)\) and \(\mathcal S(X_2)\) and noting that \(\|\mathcal S(X)\|_{\mathrm F}=\sqrt2\,\|X\|_{\mathrm F}\) yields the result. Section~SM2.4 gives the entrywise calculation. \hfill$\square$

\textbf{Proof of Proposition 4.7.}
Since \(B_rp_j=\beta_r(\lambda_j)p_j\) and \(p_jp_j^\top\) is a symmetric idempotent rank-one projection, induction using \eqref{eq:rank-one} and \eqref{eq:scalar} gives
\(\widehat B_r=B_r+\bigl(\widehat z_r-\beta_r(\lambda_j)\bigr)p_jp_j^\top\)
and hence
\(Z_t=B_t+\bigl(z_t-\beta_t(\lambda_j)\bigr)p_jp_j^\top\).
Moreover,
\(\langle B_t-\beta_t(\lambda_j)p_jp_j^\top,\,p_jp_j^\top\rangle_{\mathrm F}
=p_j^\top B_tp_j-\beta_t(\lambda_j)=0\),
so by orthogonality
\[
\|Z_t\|_{\mathrm F}^2
=\|B_t\|_{\mathrm F}^2-\beta_t(\lambda_j)^2+z_t^2
=V_t^2-\beta_t(\lambda_j)^2+z_t^2.
\]
Because \(\|E_t\|_{\mathrm F}=|\xi_t|\,\|p_jp_j^\top\|_{\mathrm F}=|\xi_t|\), condition \eqref{eq:admissible} guarantees that each \(E_t\) satisfies \eqref{eq:model}.

At the output,
\(\widehat Y-Y=\bigl(\widehat z_S-\beta_S(\lambda_j)\bigr)p_jp_j^\top X\).
Since \(\|p_jp_j^\top X\|_{\mathrm F}^2=p_j^\top XX^\top p_j=\lambda_j\), it follows that
\[
\|\widehat Y-Y\|_{\mathrm F}
=\sqrt{\lambda_j}\,\bigl|\widehat z_S-\beta_S(\lambda_j)\bigr|.
\]
Feasibility of the sequence establishes \eqref{eq:lower}. \hfill$\square$

\textbf{Proof of Corollary 4.8.}
Let \(\mathcal P_\tau:=\{\pi\in\mathcal P:\mathcal E_{\mathcal X,\mathcal F}(\pi)\leq\tau\}\) be the set of all assignments meeting the tolerance. By construction,
\(\mathcal C_\tau\subseteq\mathcal P_\tau\subseteq\mathcal P\setminus\mathcal R_\tau\).
Minimizing \(k(\pi)\) over each set yields \eqref{eq:bracket}. \hfill$\square$

\section{Spectral interval bounds}

\subsection{The joint worst case on a continuous interval}

Let \(\mathcal A(x,y):=(\mathcal A_s(x,y))_{s=1}^r\) on the compact square \(I^2\), and let \(\mathcal C\) be the convex hull of its image. For \(r>0\), there is a strictly positive point of \(\mathcal C\), obtained by averaging one point with positive entry for each active row. The argument of Proposition~3.5 gives a positive maximizer \(z^\star\) of \(\phi(z):=\sum_s\sqrt{z_s}\) on \(\mathcal C\). For any \(\alpha\in\Delta_r^\circ\), Cauchy--Schwarz gives
\[
\phi(z)^2\leq\sum_s\frac{z_s}{\alpha_s}.
\]
Conversely, choosing \(\alpha_s=\sqrt{z_s^\star}/\phi(z^\star)\), the supporting hyperplane inequality
\(\nabla\phi(z^\star)^\top(z-z^\star)\leq0\) for all \(z\in\mathcal C\) yields
\[
\sum_s\frac{\mathcal A_s(x,y)}{\alpha_s}
=\phi(z^\star)\sum_s\frac{\mathcal A_s(x,y)}{\sqrt{z_s^\star}}
\leq\phi(z^\star)^2
\]
for all \((x,y)\in I^2\). Thus \(\Gamma_I(v)=\phi(z^\star)\).

All pairs used by a given spectrum belong to \(I^2\). Conversely, the exposed face through \(z^\star\) has dimension at most \(r-1\). As in Proposition~3.5, \(z^\star\) is a convex combination of at most \(r\) points of the image on this face. A spectrum of length \(m\geq2r\) can include both entries of every selected pair and fill the remaining positions by repetition. The primal formula \eqref{eq:primal} then attains \(\Gamma_I(v)\). If \(a=0\) and full row rank is required, replacing zero eigenvalues by positive numbers tending to zero gives the same supremum by continuity. This establishes the assertion of Theorem~4.4 for any fixed budget vector \(v\). The finite recurrence additionally requires the uniform budgets of \eqref{eq:uniform}.

\subsection{Extrema on a Chebyshev grid}

\textbf{Lemma C.1 (Grid bound for nonnegative polynomials).}
Let \(P\) be a nonnegative polynomial of total degree at most \(D\) on \(I^2\). For \(J>D/2\),
\[
\max_{I^2}P
\leq
\sec^2\!\left(\frac{\pi D}{4J}\right)
\max_{0\leq i,j\leq J}P(x_i,x_j).
\]

\textbf{Proof.}
The zero polynomial is immediate. Otherwise, let \(M:=\max_{I^2}P>0\). Affinely rescale the square to \([-1,1]^2\) and set \(f:=2P/M-1\). The polynomial angle inequality on the cube~\cite[eqs.~(2)--(3)]{pvgrid} gives
\[
|\arccos f(u)-\arccos f(v)|
\leq D\max_{j=1,2}|\arccos u_j-\arccos v_j|.
\]
Choose \(u\) to maximize \(P\) and \(v\) to be a nearest grid point in angle. Since \(f(u)=1\) and the angular distance in each coordinate is at most \(\pi/(2J)\), we obtain
\[
P(v)=\frac{M}{2}\bigl(1+f(v)\bigr)
\geq M\cos^2\!\left(\frac{\pi D}{4J}\right),
\]
as required. \hfill$\square$

The one-dimensional estimate for \(V_t\) in Section~4.3 follows by applying the same argument to \(\beta_t^2\). For numerical certification, the nodes, polynomial values, and secant factors are enclosed with outward rounding.

\subsubsection*{Additional trace information}

In the setting of Section~4.3, suppose an additional trace bound \(\operatorname{tr}G\leq T\) is known. For Frobenius-normalized inputs with \(\operatorname{tr}G=\|X\|_{\mathrm F}^2\leq1\), one may take \(T=1\). Summing over the eigenvalues of \(G\) shows that any affine majorant \(\beta_t(x)^2\leq A+Bx\) on \(I\) with \(B\geq0\) yields
\[
V_t^2
=\sum_{i=1}^m\beta_t(\lambda_i)^2
\leq\min\bigl\{m\overline V_t^{\,2},\,mA+BT\bigr\}.
\]
In particular, since \(x^2\leq\lambda_+x\) on \(I\), we have
\(V_0^2\leq\min\{m\overline V_0^{\,2},\,\lambda_+T\}\).

\subsection{Enclosing the output interval}

To enclose the singular value interval for the next block, we apply the univariate estimate in Appendix~C.2 to \((f(s)-c)^2\) for a scalar \(c\). Taking the square root gives \(R\geq\max_{s\in[a,b]}|f(s)-c|\), and hence
\[
\max\{0,|c|-R\}\leq|f(s)|\leq|c|+R.
\]
We choose \(c\) as the midpoint of the extreme grid values and expand the resulting interval as in Section~4.4.

\setcounter{table}{0}
\renewcommand{\theHtable}{appD.\arabic{table}}

\section{Verification of common precision assignments}

\subsection{Uniform upper bounds}

We treat the supplied binary64 coefficients as exact real numbers. After \(\ell\) squares, the degree bounds in Theorem~4.4 are \(2(2^\ell-1)\) for an intermediate matrix and \(2(2^\ell-1)+1\) for the rectangular output. The spectral grid has \(J+1\) Chebyshev--Lobatto nodes per axis. A separate Chebyshev--Lobatto grid with \(K+1\) nodes is used to bound norms, output singular values, and the derivatives in Proposition~4.6.

Let \(L_{sq}\) bound the absolute propagation coefficient from source \(s\) at coordinate \(q\), including the grid factor in \eqref{eq:mesh-factor}. Replacing each group \(\mathcal Q_j\) of adjacent coordinates by its componentwise maximum \(\widetilde L_{sj}:=\max_{q\in\mathcal Q_j}L_{sq}\) preserves an upper bound because
\[
\max_q\sum_s\frac{v_s^2L_{sq}^2}{\alpha_s}
\leq
\max_j\sum_s\frac{v_s^2\widetilde L_{sj}^2}{\alpha_s}.
\]
A column dominated componentwise by another column can be removed without changing the maximum.

For Table~\ref{tab:4}, we use \(J=1{,}024\), \(K=16{,}384\), and groups of four. The independent check in Section~SM4.3 of the supplement omits grouping and doubles \(K\), yielding the refined seven-store bound at \(M=3{,}072\) in Table~\ref{tab:3}. For the seven-store bounds at \(M=2{,}048\), \(2{,}560\), and \(3{,}584\), we use \(J=512\) and \(K=32{,}768\) without grouping. The eleven-store bounds and the eight-store bound at \(M=16{,}384\) use groups of four with \(J=512\) and \(K=16{,}384\).

We enclose the grid nodes, propagation coefficients, and secant factors by outward rounding. Given positive candidate weights \(b\) from Algorithm~1, we independently evaluate
\[
U^2=
\left(\sum_s b_s\right)
\max_q\sum_s\frac{v_s^2L_{sq}^2}{b_s}
\]
on the retained columns, using \(\widetilde L\) in place of \(L\) when grouping is applied. We check the range of the assigned format at each store and combine the two block bounds using \eqref{eq:blocks}.

\subsection{Necessity of seven FP32 stores}

For the interval \([3/8,3/4]\), all witnesses in Proposition~5.1 have the form \(X=\operatorname{diag}(x,z,\ldots,z)\) and \(E_t=\xi_te_1e_1^\top\). Since only the first diagonal entry is perturbed, we need only track its perturbed and exact values and the common value of the remaining entries through both blocks. If the matrix immediately before store \(t\) is \(\operatorname{diag}(a,b,\ldots,b)\), the relative part of the FP16 budget alone permits the perturbation whenever
\[
(2^{11}\xi_t)^2\leq a^2+(m-1)b^2.
\]
In Tables~\ref{tab:sevenlower} and~\ref{tab:wide}, we number the stores from one in evaluation order and set all unlisted perturbations to zero.

\begin{table}[htbp]
\centering
\caption{Single-source witnesses on \([3/8,3/4]\). Normalized errors are verified in rational arithmetic and rounded down.}
\label{tab:sevenlower}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccccccc@{}}
\toprule
Scheme & \(m\) & \(x\) & \(z\) & Position & \(\xi_t\) & Lower bound\\
\midrule
PS3-64 & 16 & \(635/1{,}024\) & \(768/1{,}024\) & 1 & \(17/16{,}384\) & 0.010324\\
PS3-55 & 16 & \(187/256\) & \(184/256\) & 2 & \(1/2{,}048\) & 0.030116\\
PS3-55 & 16 & \(189/256\) & \(128/256\) & 3 & \(13/2{,}048\) & 0.010665\\
PS3-64 & 64 & \(145/256\) & \(145/256\) & 4 & \(-15/1{,}024\) & 0.010377\\
PS3-64 & 512 & \(341/512\) & \(347/512\) & 5 & \(-71/4{,}096\) & 0.010354\\
PS2-55 & 2,048 & \(287/512\) & \(370/512\) & 7 & \(-157/16{,}384\) & 0.010077\\
\bottomrule
\end{tabular}
\end{table}

The six single-source witnesses in Table~\ref{tab:sevenlower} force FP32 at the listed positions. The joint witness in Proposition~5.1 gives a normalized error of at least \(0.010147202028\), forcing FP32 at one or more of positions \(6\), \(8\), \(9\), and \(10\). Of the \(2^6=64\) assignments satisfying the six single-source requirements, four violate this additional condition. Together these seven witnesses therefore exclude \(4{,}096-60=4{,}036\) assignments. Of the 60 remaining, only the four seven-store candidates in Table~\ref{tab:4} use seven FP32 stores.

At \(M=16{,}384\), an additional PS2-55 witness with \(m=16{,}384\), \(x=143/256\), \(z=185/256\), and only \(\xi_8=61/512\) nonzero gives a normalized error of at least \(0.016403973469\). This forces FP32 at position \(8\), excluding \(4{,}064\) assignments in total and leaving \eqref{eq:seven} as the only seven-store candidate. Its feasibility remains unresolved, whereas keeping the first eight stores in FP32 suffices.

\subsection{Necessity of eleven FP32 stores}

For the wider interval \((0,1]\), we allow perturbations in the leading \(2\times2\) block. With
\[
X=\operatorname{diag}(x,y,b,\ldots,b),
\qquad
E_t=
\begin{pmatrix}
a_t&c_t\\
c_t&d_t
\end{pmatrix}
\oplus0_{m-2},
\]
both polynomial blocks preserve the form \(Z_t=C_t\oplus z_tI_{m-2}\) of the matrix immediately before each store. The FP16 relative budget condition becomes
\[
a_t^2+d_t^2+2c_t^2
\leq2^{-22}\bigl(\|C_t\|_{\mathrm F}^2+(m-2)z_t^2\bigr).
\]
Starting from the exact binary64 values of the inputs and perturbations, we enclose the exact and perturbed trajectories using outward-rounded fixed-point intervals with 320 fractional bits. We check the perturbation budget and the format range at each store.

The complete input and perturbation data for the twelve witnesses in Table~\ref{tab:wide} are provided in the accompanying PolarCert package. The file \texttt{experiments/interval/lower/original.json} records the binary64 values in hexadecimal notation, with store indices starting at zero. The accompanying script \texttt{original.py} verifies the perturbation budgets and the reported lower bounds.

\begin{table}[htbp]
\centering
\caption{Violations for \((0,1]\) with perturbations only at the listed stores. Normalized lower bounds are rounded down.}
\label{tab:wide}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccc@{}}
\toprule
Positions & Scheme & \(m\) & Lower bound\\
\midrule
1 & PS3-55 & 256 & 0.137901\\
2 & PS3-55 & 256 & 0.298459\\
3 & PS3-55 & 256 & 0.299131\\
4 & PS3-64 & 256 & 0.033223\\
5 & PS3-55 & 256 & 0.032286\\
6 & PS3-55 & 256 & 0.137466\\
7 & PS3-55 & 16 & 0.039715\\
8 & PS2-55 & 256 & 0.021269\\
12 & PS3-55 & 256 & 0.011596\\
9, 10 & PS3-55 & 256 & 0.011974\\
9, 11 & PS3-55 & 256 & 0.012046\\
10, 11 & PS3-55 & 256 & 0.011694\\
\bottomrule
\end{tabular}
\end{table}

The first nine rows of Table~\ref{tab:wide} force FP32 at positions \(1\) through \(8\) and \(12\). The last three rule out every pair of FP16 stores among positions \(9\), \(10\), and \(11\). At least \(9+2=11\) FP32 stores are therefore necessary, matching the upper bound in Table~\ref{tab:3}.

\clearpage
\setcounter{section}{0}
\setcounter{table}{0}
\renewcommand{\thesection}{SM\arabic{section}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\renewcommand{\theequation}{\thesection.\arabic{equation}}
\renewcommand{\theHequation}{supp.\arabic{section}.\arabic{equation}}
\renewcommand{\thetable}{SM\arabic{table}}
\renewcommand{\theHtable}{supp.\arabic{table}}
\section*{Supplementary material}

Sections SM1--SM3 develop the quintic examples and additional error bounds.
Sections SM4 and SM5 give the CPU and GPU experiments, respectively.
Unprefixed references to sections, results, equations, tables, and algorithms refer to the main article.

\section{Single-source gains and joint errors for the quintic iteration}

For a perturbation at the initial Gram matrix, the coefficient also takes the familiar divided-difference form~\cite{higham,thomas}
\[
H_0(x,y)=
\begin{cases}
\displaystyle\frac{p(x)-p(y)}{x-y}, & x\ne y,\\[6pt]
p'(x), & x=y,
\end{cases}
\]
which follows directly from the Fr\'echet derivative of a matrix polynomial. Recurrence \textup{(\ref{eq:recurrence})} extends this formula to perturbations injected at any intermediate store along the actual sequence of operations that follows.

\textbf{Example SM1.1 (Directions of maximum gain).} In the quintic iteration of Section~3.1, take \(G=\operatorname{diag}(1/3,1)\), and let \(E_0\) and \(E_1\) be the perturbations introduced on storing \(B_0\) and \(B_1\), respectively. Writing \(t_{ij}:=(\lambda_i+\lambda_j)/2\), the propagation coefficients are
\[
k_{0q}=\sqrt{t_{ij}}\frac{6t_{ij}-10}{8}, \qquad k_{1q}=\sqrt{t_{ij}},
\]
whose squares on the three spectral coordinates are given below.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccc@{}}\toprule
Coordinate $q$ & $k_{0q}^2$ & $k_{1q}^2$\\\midrule
\((1,1)\) & \(1/3\) & \(1/3\)\\
\((1,2)\) & \(\mathbf{3/8}\) & \(2/3\)\\
\((2,2)\) & \(1/4\) & \(\mathbf{1}\)\\
\bottomrule\end{tabular}\end{center}

By Corollary~3.2, \(\kappa_0=\sqrt{3/8}\) and \(\kappa_1=1\). The first perturbation attains its largest gain on the off-diagonal coordinate \((1,2)\), whereas the second attains its largest gain on the diagonal coordinate \((2,2)\). Because these two directions are orthogonal in the output space, the sum of the norms of their individual worst-case contributions exceeds the norm of their sum.

Knowing the exact individual gains therefore still leaves open how the maximizing directions of different sources align.

\textbf{Example SM1.2 (Joint worst case for the quintic).} In Example~SM1.1, the two stores attain their largest gains on \((1,2)\) and \((2,2)\), respectively, so Corollary~3.4 shows that the separate bound is strict whenever both budgets are positive.

For an explicit value, take \(\varepsilon_0=\epsilon\) and \(\varepsilon_1=\sqrt{3/8}\,\epsilon\) with \(\epsilon>0\). Ordering the coordinates as \((1,1),(1,2),(2,2)\) and setting \(A_{sq}:=\varepsilon_s^2k_{sq}^2\), we obtain
\[
A=\epsilon^2
\begin{pmatrix}
\frac13&\frac38&\frac14\\[3pt]
\frac18&\frac14&\frac38
\end{pmatrix}.
\]
Because both entries of the first column are smaller than those of the second, moving any positive weight from the first column to the second increases the objective in \textup{(\ref{eq:primal})}. Swapping the remaining two columns merely interchanges the two rows of \(A\), leaving the objective in \textup{(\ref{eq:primal})} unchanged; by concavity, we may therefore take \(w^\star=(0,\frac12,\frac12)^\top\). Substituting into \textup{(\ref{eq:primal})} yields \(\Gamma(\varepsilon) = 2\epsilon\sqrt{5/16} = \frac{\sqrt5}{2}\epsilon\), whereas the separate bound gives \(\varepsilon_0\kappa_0+\varepsilon_1\kappa_1 = \sqrt{\frac32}\epsilon\). Thus
\[
\underbrace{\frac{\sqrt5}{2}\epsilon}_{\text{joint worst case}} < \underbrace{\sqrt{\frac32}\epsilon}_{\text{separate bound}}.
\]
Here the worst-case output direction combines two spectral coordinates even though each source attains its individual maximum on a single coordinate.

\textbf{Example SM1.3 (One exchange).} Returning to the matrix of Example~SM1.2,
\[
A=\epsilon^2
\begin{pmatrix}
\frac13&\frac38&\frac14\\[3pt]
\frac18&\frac14&\frac38
\end{pmatrix},
\]
Algorithm~1 may initialize at the second coordinate, \(w^{(0)}=(0,1,0)^\top\), since the second and third coordinates tie for the maximum in Step~3. The third coordinate has the largest gradient component while only the second carries positive weight. Transferring weight from the second coordinate to the third gives the line objective
\[
\psi(\gamma) = \epsilon\left(\sqrt{\frac38-\frac{\gamma}{8}}+\sqrt{\frac14+\frac{\gamma}{8}}\right), \qquad 0\leq\gamma\leq1.
\]
Solving \(\psi'(\gamma)=0\) yields \(\gamma=\frac12\) and hence \(w^{(1)}=(0,\frac12,\frac12)^\top\). The two sources now contribute equally, giving upper-bound weights \(\alpha_0=\alpha_1=\frac12\). Substituting into \textup{(\ref{eq:primal})} and \textup{(\ref{eq:dual})} yields \(L=U=\frac{\sqrt5}{2}\epsilon\), recovering the exact joint error of Example~SM1.2 in a single exchange.

\section{Further bounds for finite perturbations}
\subsection{Quadratic constraints on the joint error}

In Theorem~4.1, separate budgets are assigned via \(\|F_t\|_{\mathrm F}\leq\varepsilon_t+|a_t|d_{i_t}^{\,2}\) before solving the joint problem. Yet the quadratic perturbation depends on the actual incoming error: when \(\|\Delta_{i_t}\|_{\mathrm F}\) is much smaller than \(d_{i_t}\), the term \(a_t\Delta_{i_t}^{\,2}\) cannot attain its full budget \(q_t\).

We can retain this dependence with an additional quadratic constraint. For \(v_t>0\) and \(d_{i_t}>0\), define
\[
R_t := \frac{F_t}{v_t}, \qquad T_t := \frac{\Delta_{i_t}}{d_{i_t}}, \qquad \rho_t := 1-\left(\frac{\varepsilon_t}{v_t}\right)^2.
\]
By Proposition~4.2, \(\|R_t\|_{\mathrm F}\leq1\) and \(\|T_t\|_{\mathrm F}\leq1\). Setting \(z:=\|T_t\|_{\mathrm F}^2\in[0,1]\), we have \(\|a_t\Delta_{i_t}^{\,2}\|_{\mathrm F}\leq |a_t|\,\|\Delta_{i_t}\|_{\mathrm F}^2 = q_t z\), and hence (using \(v_t=\varepsilon_t+q_t\))
\[
\|R_t\|_{\mathrm F}^2 \leq \left(\frac{\varepsilon_t+q_tz}{v_t}\right)^2 \leq (1-z)\left(\frac{\varepsilon_t}{v_t}\right)^2+z,
\]
where the second inequality bounds a convex quadratic on \([0,1]\) by the secant joining its endpoints. Rearranging gives
\begin{equation}\label{eq:quadratic}
\|R_t\|_{\mathrm F}^2 \leq 1-\rho_t+\rho_t\|T_t\|_{\mathrm F}^2.
\end{equation}
When the incoming error reaches its upper bound, \eqref{eq:quadratic} reduces to the original unit-ball constraint; when it is smaller, \eqref{eq:quadratic} restricts the admissible magnitude of the current source accordingly.

Because \textup{(\ref{eq:finite-recurrence})} expresses \(\Delta_{i_t}\) linearly in terms of earlier \(F_s\), inequality \eqref{eq:quadratic} couples the sources through a quadratic constraint that can be adjoined to the norm constraints at the output. Using the shared spectral coordinates of Section~3, the resulting semidefinite program again decomposes into small constraints sharing scalar multipliers. This refinement keeps the intermediate radii from \textup{(\ref{eq:radii})} unchanged and applies with either separate or stepwise joint propagation.

In the notation of Section~4, write the effective perturbations as \(F_s=v_sR_s\) with \(\|R_s\|_{\mathrm F}\leq1\) (taking \(R_s:=0\) when \(v_s=0\)). In the Frobenius-orthonormal basis of Section~3.2, let \(x_{sq}\) denote the component of \(P^\top R_sP\) at spectral coordinate \(q\), and set \(x_q:=(x_{0q},\ldots,x_{Sq})^\top\). Then
\begin{equation}\label{eq:balls}
\sum_q x_{sq}^2 \leq 1, \qquad 0\leq s\leq S.
\end{equation}
For each \(q\), define \(c_q:=(v_0k_{0q},\ldots,v_Sk_{Sq})^\top\). By Theorem~4.1,
\begin{equation}\label{eq:output}
\|\widehat Y-Y\|_{\mathrm F}^2 = \sum_q (c_q^\top x_q)^2.
\end{equation}
The accumulated error entering square \(t\) is \(\Delta_{i_t}\); by \textup{(\ref{eq:finite-recurrence})} and Proposition~3.1, its component at \(q=(i,j)\) is \(\sum_{s=0}^{i_t}v_sh_{i_t,s}(\lambda_i,\lambda_j)x_{sq}\). For \(d_{i_t}>0\), define \(g_{tq}\in\mathbb R^{S+1}\) with entries
\[
(g_{tq})_s :=
\begin{cases}
\displaystyle\frac{v_sh_{i_t,s}(\lambda_i,\lambda_j)}{d_{i_t}}, & s\leq i_t,\\[8pt]
0, & s>i_t,
\end{cases}
\]
so that \(\|T_t\|_{\mathrm F}^2=\sum_q (g_{tq}^\top x_q)^2\). Substituting this expression into \eqref{eq:quadratic} gives
\begin{equation}\label{eq:coupling}
\sum_q x_{tq}^2 - \rho_t\sum_q (g_{tq}^\top x_q)^2 \leq 1-\rho_t.
\end{equation}
Let \(\mathcal T:=\{t\in\{1,\ldots,S\}:q_t>0\text{ and }d_{i_t}>0\}\) be the index set of nontrivial quadratic terms; for \(t\notin\mathcal T\), no additional constraint \eqref{eq:coupling} is needed.

\textbf{Proposition SM2.1 (Finite error bound with quadratic constraints).} Suppose nonnegative multipliers \(\zeta_s\) and \(\theta_s\) satisfy \(0\leq\theta_s\leq\zeta_s\) for all \(s\), with \(\theta_s=0\) whenever \(s\notin\mathcal T\), and at every coordinate \(q\),
\begin{equation}\label{eq:lmi}
\operatorname{diag}(\zeta) - c_qc_q^\top - \sum_{t\in\mathcal T}\rho_t\theta_tg_{tq}g_{tq}^\top \succeq 0.
\end{equation}
Then the finite output error satisfies
\begin{equation}\label{eq:strengthened}
\|\widehat Y-Y\|_{\mathrm F}^2 \leq \sum_{s=0}^{S}\zeta_s - \sum_{t\in\mathcal T}\rho_t\theta_t.
\end{equation}

\textbf{Proof.} Multiplying \eqref{eq:lmi} on the left by \(x_q^\top\) and on the right by \(x_q\) gives
\[
(c_q^\top x_q)^2 \leq \sum_s \zeta_s x_{sq}^2 - \sum_{t\in\mathcal T}\rho_t\theta_t(g_{tq}^\top x_q)^2.
\]
Summing over all coordinates \(q\), applying \eqref{eq:output}, and regrouping terms yields
\[
\|\widehat Y-Y\|_{\mathrm F}^2 \leq \sum_s(\zeta_s-\theta_s)\sum_q x_{sq}^2 + \sum_{t\in\mathcal T}\theta_t\left[\sum_q x_{tq}^2 - \rho_t\sum_q (g_{tq}^\top x_q)^2\right].
\]
Because \(\zeta_s-\theta_s\geq0\) and \(\theta_t\geq0\), applying \eqref{eq:balls} and \eqref{eq:coupling} to the two sums respectively gives
\[
\|\widehat Y-Y\|_{\mathrm F}^2 \leq \sum_s(\zeta_s-\theta_s) + \sum_{t\in\mathcal T}\theta_t(1-\rho_t) = \sum_s\zeta_s - \sum_{t\in\mathcal T}\rho_t\theta_t.
\]
\hfill$\square$

Minimizing the right-hand side of \eqref{eq:strengthened} over feasible multipliers yields the strengthened bound. Setting all \(\theta_t=0\) reduces the problem to
\[
\begin{aligned}
\underset{\zeta\geq0}{\operatorname{minimize}}~ & \sum_s \zeta_s\\
\operatorname{subject\ to}~ & \operatorname{diag}(\zeta)-c_qc_q^\top\succeq0, \qquad q=1,\ldots,N,
\end{aligned}
\]
whose optimal value equals \(\Gamma(v_0,\ldots,v_S)^2\) by the Schur complement and Theorem~3.3. For fixed intermediate radii, the optimal bound obtained by incorporating \eqref{eq:coupling} is therefore at least as tight as the original joint bound. Because certification via \eqref{eq:strengthened} requires only feasible multipliers, we compute candidate multipliers in floating point and then verify \eqref{eq:lmi} and evaluate the bound with outward rounding.

\subsection{Controlling the spectral norm before a square}

Writing \(\bar d_i:=d_i/\sqrt m\), the normalized quadratic budget in \textup{(\ref{eq:radii})} takes the form \(q_t/\sqrt m=|a_t|\sqrt m\,\bar d_{i_t}^{\,2}\) and can therefore grow with matrix order even at a fixed normalized incoming radius. This dependence already appears in the quintic iteration \(B_1=(15I-10G+3G^2)/8\): for \(XX^\top=I_m\), setting \(e:=u_0\sqrt m\), \(E_0:=-e\,pp^\top\) for a unit vector \(p\), and \(E_1:=0\) defines an admissible perturbation under \textup{(\ref{eq:model})}. Along \(p\) the linear and quadratic terms share the same sign, so Theorem~4.1 yields
\[
\frac{\|\widehat Y-Y\|_{\mathrm F}}{\sqrt m} = \frac{e/2+3e^2/8}{\sqrt m} = \frac{u_0}{2}+\frac38u_0^2\sqrt m.
\]
Thus a \(\sqrt m\) growth term can arise even when \(G\) is perfectly conditioned—despite both exact matrices equaling \(I_m\) and rounding without error in FP16 and FP32—because the normwise model \textup{(\ref{eq:model})} permits the entire Frobenius budget to concentrate along a single direction.

More generally, for \(B_t\ne0\) the leading term in the local budget is \(u_t V_t=u_t\|B_t\|_2\sqrt{\operatorname{srank}(B_t)}\), where \(\operatorname{srank}(B_t):=\|B_t\|_{\mathrm F}^2/\|B_t\|_2^2\) is the stable rank. At fixed \(\|B_t\|_2\), spectra with many values of \(|\beta_t(\lambda_j)|\) near the maximum enlarge this budget. Whether the incoming error can concentrate in a single direction also depends on the propagation coefficients; whenever a spectral-norm bound \(\|\Delta_{i_t}\|_2\leq s_{i_t}\) is available, the quadratic budget can be tightened to \(q_t:=|a_t|\min\{d_{i_t}^{\,2},\,s_{i_t}d_{i_t}\}\), as developed below.

In the symmetric model let \(i=i_t\) and combine equal eigenvalues into \(d\) classes with values \(\lambda_1,\ldots,\lambda_d\). Write \(H_{s,jk}=h_{i,s}(\lambda_j,\lambda_k)\) for \(0\leq s\leq i\), including \(H_{i,jk}=1\). Given bounds \(v_s\) on the effective sources, let \(S_i\) denote the maximum of \(\|\Delta_i\|_2\) when the sources range independently over their symmetric Frobenius balls.

\textbf{Proposition SM2.2 (Spectral norm of an intermediate error).} Under these assumptions,
\begin{equation}\label{eq:product-weights}
 S_i=\max_{p\in\Delta_d}
 \sum_{s=0}^{i} v_s\left(\sum_{j,k=1}^{d} H_{s,jk}^2 p_jp_k\right)^{1/2}.
\end{equation}

\textbf{Proof.} Maximize \(|u^\top\Delta_i u|\) over unit vectors \(u\). For fixed \(u\), each source contributes the Frobenius support function evaluated at the symmetric matrix obtained by multiplying the entries of \(P^\top uu^\top P\) by the corresponding propagation coefficients. Grouping the squared components of \(P^\top u\) in each eigenspace gives \(p_j\). Equality follows by aligning each independent source with its support direction. All probability vectors \(p\) are attainable. The symmetric spectral coordinates thus have weights \(p_j^2\) on the diagonal and \(2p_jp_k\) off the diagonal. Allowing arbitrary weights gives the joint Frobenius bound. \hfill$\square$

A simple upper bound for \eqref{eq:product-weights} uses the quantities already computed in the dual problem. Select any positive simplex weights \(\alpha_s\) for the active sources, and put
\[
 M_{jk}=\sum_s v_s^2 H_{s,jk}^2/\alpha_s,\quad
 T=\max_{j,k} M_{jk},\qquad
 \chi=\left(\sum_{j=1}^d\frac{1}{T-M_{jj}}\right)^{-1},
\]
with \(\chi=0\) if any diagonal entry equals \(T\). Weighted Cauchy--Schwarz first gives \(S_i^2\leq\max_{p\in\Delta_d}p^\top M p\). For each such \(p\),
\[
 T-p^\top M p
 =\sum_{j,k}(T-M_{jk})p_jp_k
 \geq \sum_j(T-M_{jj})p_j^2\geq\chi,
\]
where the last inequality follows from \(\sum_jp_j=1\). Thus for a symmetric incoming error one may use
\begin{equation}\label{eq:reduced-budget}
 s_i=\min\{d_i,\sqrt{T-\chi}\},\qquad q_t=|a_t|d_i s_i
\end{equation}
in the basic recurrence \textup{(\ref{eq:radii})}, since \(\|\Delta_i^2\|_{\mathrm F}\leq\|\Delta_i\|_2\|\Delta_i\|_{\mathrm F}\). Take \(s_i=0\) if no source is active. Computing the correction requires only the diagonal entries and the maximum.

\textbf{Combining the bound with Section~SM2.1.}
For a reduced budget in \eqref{eq:reduced-budget}, put \(z=\|\Delta_i\|_{\mathrm F}^2/d_i^2\) when \(d_i>0\). Then \(\|a_t\Delta_i^2\|_{\mathrm F}\leq q_t\sqrt z\), and for \(v_t>0\)
\[
 \|R_t\|_{\mathrm F}^2\leq
 \left(\frac{\varepsilon_t+q_t\sqrt z}{v_t}\right)^2
 \leq \frac{\varepsilon_t}{v_t}+\frac{q_t}{v_t}z.
\]
The last step is convexity of the square with weights \(\varepsilon_t/v_t\) and \(q_t/v_t\). Use \(\rho_t=q_t/v_t\) in Section~SM2.1 for these reduced steps. The original secant coefficient in \eqref{eq:quadratic} uses the stronger dependence \(q_t z\) available with the original budget. Both complete certificates are valid, so one may retain the smaller verified upper bound.

Section~5.2 uses the original budget and coefficient.

\subsection{Arithmetic roundoff and nonsymmetric perturbations}

If the operations preceding store \(t\) introduce an additional symmetric arithmetic error \(D_t\) with \(\|D_t\|_{\mathrm F}\leq\mu_t\), the effective source in \textup{(\ref{eq:finite-recurrence})} becomes \(F_t:=a_t\Delta_{i_t}^{\,2}+D_t+E_t\). The recurrence \textup{(\ref{eq:radii})} then modifies directly to \(r_t:=\Gamma_t(v_0,\ldots,v_{t-1})+q_t+\mu_t\) and \(v_t:=q_t+\mu_t+\varepsilon_t\) (with no quadratic or propagated term at the initial store), and any final multiplication error budget is added directly to the output bound. The following analysis extends this recurrence to nonsymmetric perturbations using ordered eigenvalue pairs.

Let \(\Phi_t\) denote the exact right-hand side of \textup{(\ref{eq:evaluation})} evaluated on its arguments, with \(\Phi_0=G\). Write
\[
 Z_t=\Phi_t(\widehat B)+D_t,\qquad
 \widehat B_t=Z_t+E_t,\qquad
 \widehat Y=\widehat B_S X+D_Y.
\]
Here \(D_t\) collects the arithmetic errors incurred before the current store, and \(D_Y\) includes any final output rounding. We allow the computed matrices to lose symmetry. Assume the operations are within range and that \(\|D_t\|_{\mathrm F}\leq\mu_t\) and \(\|D_Y\|_{\mathrm F}\leq\mu_Y\). Each \(\mu_t\) may depend on bounds already computed for earlier operands.

Define \(\Gamma_{\mathrm{gen}}\) by allowing arbitrary real square perturbations in \textup{(\ref{eq:joint})}.

\textbf{Proposition SM2.3 (Certification with arithmetic roundoff and nonsymmetric perturbations).} The variational formulas of Theorem~3.3 hold for \(\Gamma_{\mathrm{gen}}\) with the same \(N=m(m+1)/2\) coordinates and the coefficients
\begin{equation}\label{eq:general-gain}
 k^{\mathrm{gen}}_{s,(i,j)}
 =\sqrt{\max\{\lambda_i,\lambda_j\}}\,H_s(\lambda_i,\lambda_j),\qquad i\leq j .
\end{equation}
For the same vector of budgets \(v\),
\(\Gamma(v)\leq\Gamma_{\mathrm{gen}}(v)\leq\sqrt2\,\Gamma(v)\).
All intermediate norms \(\Gamma_t\) remain unchanged. Set \(q_0=\Gamma_0=0\), use \(q_t=|a_t|d_{i_t}^2\) for \(t\geq1\), and compute
\begin{equation}\label{eq:arithmetic-radii}
\begin{aligned}
 r_t&=\Gamma_t(v_0,\ldots,v_{t-1})+q_t+\mu_t,&
 \varepsilon_t&=u_t(V_t+r_t)+m\nu_t,\\
 d_t&=r_t+\varepsilon_t,&
 v_t&=q_t+\mu_t+\varepsilon_t .
\end{aligned}
\end{equation}
If every store satisfies \(V_t+r_t\leq\Omega_t\), then
\(\|\widehat Y-Y\|_{\mathrm F}\leq\Gamma_{\mathrm{gen}}(v)+\mu_Y\).
When symmetry is preserved throughout the square matrices, \(\Gamma(v)\) suffices.

\textbf{Proof.}
The entrywise recurrence \textup{(\ref{eq:recurrence})} holds for an arbitrary perturbation. For an arbitrary real matrix \(M\),
\(\|PMP^\top X\|_{\mathrm F}^2=\sum_{i,j}\lambda_j M_{ij}^2\).
Thus in the ordered coordinates the squared gains are \(\lambda_jH_s(\lambda_i,\lambda_j)^2\). Since \(H_s(x,y)=H_s(y,x)\), one orientation of each pair dominates the other for every source. Moving all its weight to the larger orientation in \textup{(\ref{eq:primal})} gives \eqref{eq:general-gain}. For an intermediate square matrix both orientations have equal gains. Comparing \(\max\{\lambda_i,\lambda_j\}\) with \((\lambda_i+\lambda_j)/2\) proves the factor \(\sqrt2\). Finally, the effective source in Theorem~4.1 becomes \(F_t=D_t+E_t+a_t\Delta_{i_t}^2\), with the last term omitted at \(t=0\). The induction in Proposition~4.2 now gives \eqref{eq:arithmetic-radii} and the output bound. \hfill$\square$

\textbf{Arithmetic error budgets.} The arithmetic budget compares the actual pre-store matrix with an exact operation on the \emph{same stored operands}. For example, suppose a product with inner dimension \(k\) satisfies the componentwise estimate
\(|\operatorname{fl}(AB)-AB|
 \leq g_k |A|\,|B|+\xi_k{\bf 1}{\bf 1}^\top .\)
Here the absolute values are entrywise and \(g_k,\xi_k\) depend on the arithmetic used. For the square of \(\widehat B_i\), this gives a Frobenius budget
\(\mu=g_m(V_i+d_i)^2+m\xi_m\), since
\(\||A|\,|B|\|_{\mathrm F}\leq\|A\|_{\mathrm F}\|B\|_{\mathrm F}\).
For the initial Gram product the corresponding budget is \(g_n\|X\|_{\mathrm F}^2+m\xi_n\).

A stored matrix can supply operands in several formats. For example, if a square reads an FP16 copy of an FP32 matrix while a linear term uses the stored matrix directly, we insert the identity operation \(B_c=B_s\) in \textup{(\ref{eq:evaluation})} and round its result to FP16. The square now reads \(B_c\). Uses of the same deterministic conversion share this additional source. The two nodes have the same exact polynomial, but their perturbations follow different paths.

\subsection{The polynomial polar map and precision selection for the quintic}
\subsubsection*{Perturbation of the polynomial polar map} We give the entrywise calculation for Proposition~4.6.
For real symmetric $A=U\Lambda U^\top$ and $B=V\mathcal M V^\top$ put $C=U^\top V$. Then
\[
U^\top(A-B)V=\Lambda C-C\mathcal M,\quad
U^\top(f(A)-f(B))V=f(\Lambda)C-Cf(\mathcal M).
\]
The second $(i,j)$ entry equals the first multiplied by the divided difference at $\lambda_i,\mu_j$ when these eigenvalues are distinct and both vanish otherwise. Orthogonal invariance gives
\[
\|f(A)-f(B)\|_{\mathrm F}\le
\max_{\lambda_i\ne\mu_j}
\left|\frac{f(\lambda_i)-f(\mu_j)}{\lambda_i-\mu_j}\right|\|A-B\|_{\mathrm F},
\]
with the scalar identity case immediate. For $A=\mathcal S(X_1)$ and $B=\mathcal S(X_2)$ both spectra lie in $[-b,-a]\cup\{0\}\cup[a,b]$. The same-sign, opposite-sign and zero cases in Proposition~4.6 bound the quotient by $L_p([a,b])$. Both embedded norms acquire the same factor $\sqrt2$, completing the proof. \hfill$\square$

\subsubsection*{Finite error examples}
For the quintic iteration~\cite{bb} in the introduction, \(F_0=E_0\) and \(F_1=E_1+\frac38E_0^2\), so
\[
\widehat Y-Y = \mathcal L_0(E_0)+\mathcal L_1\left(E_1+\frac38E_0^2\right) = \frac18\bigl[3(GE_0+E_0G)-10E_0\bigr]X+\left(E_1+\frac38E_0^2\right)X.
\]
This matches the direct expansion in the introduction. When the square and the linear term read the same Gram matrix at different precisions, their contributions no longer share a single perturbation; Section~SM3 derives a necessary and sufficient condition for the final error to increase or decrease in that setting.

\textbf{Example SM2.1 (Certification for the quintic).} Return to the quintic iteration of Section~3 with \(G=\operatorname{diag}(1/3,1)\) and \(B_1=\frac18(15I-10G+3G^2)\). Direct evaluation gives \(B_1=\operatorname{diag}(3/2,1)\), so \(V_0=\sqrt{10}/3\) and \(V_1=\sqrt{13}/2\). Suppose both \(G\) and \(B_1\) are stored in FP16. The initial error radius is
\[
d_0 = v_0 = 2^{-11}\frac{\sqrt{10}}{3}+2^{-24} \approx 5.14753\times10^{-4}.
\]
From Section~3.1, \(\max_{i\leq j}|h_{1,0}(\lambda_i,\lambda_j)|=1\), so before storing \(B_1\) we have \(q_1=\frac38d_0^2\) and \(r_1=d_0+\frac38d_0^2\). This yields
\[
\begin{aligned}
\varepsilon_1 &= 2^{-11}\left(\frac{\sqrt{13}}{2}+r_1\right)+2^{-24},\\
v_1 &= \frac38d_0^2+\varepsilon_1 \approx 8.80672\times10^{-4},
\end{aligned}
\]
with both \(V_0\) and \(V_1+r_1\) well within the FP16 range.

From Example~SM1.1, the largest individual gains are \(\sqrt{3/8}\) and \(1\), so summing them separately gives \(\sqrt{3/8}\,v_0+v_1\approx1.19589\times10^{-3}\). For the same budgets, take \(w=(0,0,1)^\top\) in \textup{(\ref{eq:primal})} and \(\alpha=\frac{1}{v_0/2+v_1}(v_0/2,\,v_1)^\top\) in \textup{(\ref{eq:dual})}. Using the squared coefficients \(k_{0q}^2\) and \(k_{1q}^2\) from Example~SM1.1 together with \(v_1\geq3v_0/4\), both bounds evaluate to \(\frac12v_0+v_1\) (attained on coordinate \((2,2)\)). Theorem~3.3 therefore gives
\[
\Gamma(v_0,v_1) = \frac12v_0+v_1 \approx 1.13805\times10^{-3}.
\]
For an absolute tolerance \(\tau_{\mathrm{abs}}=1.16\times10^{-3}\), we have
\[
\Gamma(v_0,v_1) < \tau_{\mathrm{abs}} < \sqrt{\frac38}\,v_0+v_1.
\]
The joint bound thus certifies storing both matrices in FP16, whereas the separate bound exceeds the tolerance, even though both use the exact same formats and error budgets.

\textbf{Example SM2.2 (The quintic on an interval).} For the symmetric quintic on \(I\subseteq[0,1]\), set \(z:=(x+y)/2\), so that the squared gains are \(f(z):=z(10-6z)^2/64\) and \(z\). Since \(f''(z)=(216z-240)/64<0\) on \([0,1]\), replacing any mixture of spectral pairs by the diagonal pair at their mean \(z\) cannot decrease the objective in \textup{(\ref{eq:primal})}. Consequently,
\[
\Gamma_I(v_0,v_1) = \sqrt{z_*}\left(\frac{10-6z_*}{8}v_0+v_1\right), \qquad z_* := \operatorname{proj}_I\!\left(\frac{10v_0+8v_1}{18v_0}\right)
\]
for \(v_0>0\), with \(z_*:=\lambda_+\) when \(v_0=0\). The maximizing spectrum \(G=z_*I_m\) attains this bound in every dimension. In particular, for \(I=[0,1]\) and \(v_1=0<v_0\), the maximum gain \(5\sqrt5/18\) occurs strictly inside the interval at \(z_*=5/9\), so checking only the endpoints misses the worst-case direction.

\textbf{Example SM2.3 (Determining the minimum).} Tighten the absolute tolerance in Example~SM2.1 to \(\tau_{\mathrm{abs}}:=4\times10^{-4}\), and allow either FP16 or FP32 at each of \(G\) and \(B_1\).

First store \(G\) in FP16 and \(B_1\) in FP32. Since the initial store precision is unchanged, \(d_0\), \(q_1\), and \(r_1\) retain their values from Example~SM2.1, while the second local budget drops to
\[
\varepsilon_1 = 2^{-24}\left(\frac{\sqrt{13}}{2}+r_1\right)+2^{-149} < 1.08\times10^{-7}.
\]
Even the separate bound then yields
\[
\|\widehat Y-Y\|_{\mathrm F} \leq \sqrt{\frac38}\,d_0+\frac38d_0^2+\varepsilon_1 < 3.16\times10^{-4} < \tau_{\mathrm{abs}},
\]
with no overflow. Storing only \(B_1\) in FP32 therefore suffices, giving \(k^\star\leq k_{\mathrm{upper}}\leq1\).

Now consider every assignment that stores \(B_1\) in FP16. Take \(E_0=0\) and \(E_1=2^{-11}e_2e_2^\top\), where \(e_2:=(0,1)^\top\). Because \(E_0=0\), the matrix before the second store is exactly \(Z_1=B_1=\operatorname{diag}(3/2,1)\), so \(\|E_1\|_{\mathrm F} = 2^{-11} \leq 2^{-11}\|Z_1\|_{\mathrm F}+2^{-24}\). Both perturbations satisfy \textup{(\ref{eq:model})} (whether \(G\) uses FP16 or FP32) and stay well within range. Because \(\lambda_2=1\), Proposition~4.7 yields
\[
\|\widehat Y-Y\|_{\mathrm F} = 2^{-11} \approx 4.88281\times10^{-4} > \tau_{\mathrm{abs}},
\]
excluding both assignments that store \(B_1\) in FP16. The four outcomes are summarized below.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cccc@{}}\toprule
$G$ & $B_1$ & FP32 stores & Outcome\\\midrule
FP16 & FP16 & 0 & Excluded\\
FP32 & FP16 & 1 & Excluded\\
FP16 & FP32 & 1 & Certified\\
FP32 & FP32 & 2 & Certified\\
\bottomrule\end{tabular}\end{center}

Setting \(\tau:=\tau_{\mathrm{abs}}/\sqrt2\), Corollary~4.8 yields
 \(k_{\mathrm{lower}} = k^\star = k_{\mathrm{upper}} = 1,\) 
so under the normwise model exactly one FP32 store is necessary, and it must be placed at \(B_1\).

\textbf{Corollary SM2.4 (A precision assignment for the quintic).} Suppose \(m\leq 2^{19}\) and \(\|X\|_2\leq1\). For one step of the quintic iteration under \textup{(\ref{eq:model})} with exact arithmetic between stores and at the output, storing \(G\) in FP16 and \(B_1\) in FP32 guarantees
\[
\frac{\|\widehat Y-Y\|_{\mathrm F}}{\sqrt m} < 4\times10^{-4}.
\]
Among all assignments guaranteeing this tolerance across the entire class, it is the unique one using the fewest FP32 stores; moreover, for every individual input with \(0.8192<\|X\|_2\leq1\), it is also the unique minimizer of the FP32 count.

\textbf{Proof.} Set \(h:=\sqrt m\) and \(e:=2^{-11}+h\,2^{-25}\). Because \(0\leq\lambda_j\leq1\), we have \(d_0\leq he\) and \(1\leq\beta_1(\lambda_j)\leq15/8\). The propagation gain before storing \(B_1\) is at most \(5/4\); defining \(q:=3he^2/8\), we obtain \(q_1/h\leq q\) and \(r_1/h\leq 5e/4+q\), with both stores well within range. By Example~SM2.2 with \(v_1=0\), the largest output gain of the initial source is \(5\sqrt5/18\). Adding the contribution of the second source separately and using \(h<725\) and \(5\sqrt5/18<0.622\) gives
\[
\frac{\|\widehat Y-Y\|_{\mathrm F}}{h} \leq \frac{5\sqrt5}{18}e+q+2^{-24}\left(\frac{15}{8}+\frac54e+q\right)+h\,2^{-150} < 3.88\times10^{-4}.
\]

Conversely, suppose \(B_1\) is stored in FP16, and let \(p\) be a leading left singular vector of \(X\). Taking \(E_0:=0\) and \(E_1:=2^{-11}h\,pp^\top\) is admissible under \textup{(\ref{eq:model})} for either initial format because \(\|B_1\|_{\mathrm F}\geq h\). Its normalized output error is \(2^{-11}\|X\|_2\), which exceeds \(4\times10^{-4}\) precisely when \(\|X\|_2>0.8192\). Since the class includes inputs with \(\|X\|_2=1\), both optimality claims follow from Corollary~4.8. \hfill$\square$

\section{Read precision in the quintic iteration}

Section~4 assigns a single format to each store and propagates its stored value along every subsequent use. Here we instead hold two precision versions of the same matrix and vary the value supplied to just one path. For the Bj\"orck--Bowie quintic~\cite{bb} in the introduction, the resulting change in output error can be characterized exactly.

\subsection{A criterion for restoring the exact linear read}

Consider \(Y=\frac18(15I-10G+3G^2)X\) with \(G=XX^\top\), and let \(G_{\mathrm L}:=G+E\) be a low-precision representation of \(G\) with \(E=E^\top\). Compare the output when both the linear term and the square read \(G_{\mathrm L}\) with the output when the square still reads \(G_{\mathrm L}\) while the linear term reads the exact \(G\):
\[
Y_1 := \frac18(15I-10G_{\mathrm L}+3G_{\mathrm L}^2)X, ~~ Y_2 := \frac18(15I-10G+3G_{\mathrm L}^2)X,
\]
assuming all other arithmetic is exact.

\textbf{Proposition SM3.1 (Effect of restoring the linear read).} Suppose \(W:=EX\ne0\) and define
\begin{equation}\label{eq:ratio}
H := (GE+EG+E^2)X, ~~ \rho := \frac{\langle H,W\rangle_{\mathrm F}}{\|W\|_{\mathrm F}^2}.
\end{equation}
Then
\[
\rho > \frac53 \iff \|Y_2-Y\|_{\mathrm F} > \|Y_1-Y\|_{\mathrm F}, ~~
\rho < \frac53 \iff \|Y_2-Y\|_{\mathrm F} < \|Y_1-Y\|_{\mathrm F},
\]
with equality when \(\rho=5/3\). Moreover,
\begin{equation}\label{eq:range}
2\lambda_{\min}(G)-\|E\|_2 \leq \rho \leq 2\lambda_{\max}(G)+\|E\|_2.
\end{equation}

\textbf{Proof.} Expanding both errors gives \(Y_1-Y=\frac18(3H-10W)\) and \(Y_2-Y=\frac38H\). Subtracting their squared Frobenius norms yields
\begin{equation}\label{eq:difference}
\begin{aligned}
\|Y_2-Y\|_{\mathrm F}^2-\|Y_1-Y\|_{\mathrm F}^2
&= \frac1{64}\bigl(9\|H\|_{\mathrm F}^2-\|3H-10W\|_{\mathrm F}^2\bigr)\\
&= \frac1{64}\bigl(60\langle H,W\rangle_{\mathrm F}-100\|W\|_{\mathrm F}^2\bigr)
= \frac{15}{16}\|W\|_{\mathrm F}^2\left(\rho-\frac53\right),
\end{aligned}
\end{equation}
so the sign of \(\rho-5/3\) determines the ordering of the two errors.

To prove \eqref{eq:range}, write \(G=P\Lambda P^\top\) and set \(\widetilde E:=P^\top EP\). Since \(XX^\top=G\), we have \(\|W\|_{\mathrm F}^2=\sum_{i,j}\lambda_j|\widetilde E_{ij}|^2\) and \(\langle(GE+EG)X,W\rangle_{\mathrm F}=\sum_{i,j}(\lambda_i+\lambda_j)\lambda_j|\widetilde E_{ij}|^2\), whence
\[
\frac{\langle(GE+EG)X,W\rangle_{\mathrm F}}{\|W\|_{\mathrm F}^2} = \frac{\sum_{i,j}(\lambda_i+\lambda_j)\lambda_j|\widetilde E_{ij}|^2}{\sum_{i,j}\lambda_j|\widetilde E_{ij}|^2}.
\]
The right-hand side is a weighted average of the sums \(\lambda_i+\lambda_j\) and therefore lies in \([2\lambda_{\min}(G),\,2\lambda_{\max}(G)]\). For the remaining term, \(E^2X=EW\) implies \(|\langle E^2X,W\rangle_{\mathrm F}|\leq\|E\|_2\|W\|_{\mathrm F}^2\). Combining both estimates proves \eqref{eq:range}. \hfill$\square$

When \(W=0\), both read choices produce the same output. Restoring the exact linear read eliminates \(-10W/8\); by \eqref{eq:difference}, whenever this term cancels a sufficiently large fraction of the square contribution \(3H/8\), removing it increases the final error. The threshold \(5/3\) is set directly by the quintic coefficients.

\subsection{An example with exact rounding calculations}

Take
\[
X_0 := \frac1{64}\begin{pmatrix}60 & 1\\ 1 & 61\end{pmatrix}.
\]
For \(X=X_0\) and \(X=X_0/2\), we form \(G=XX^\top\) exactly and round each entry to nearest in FP16 (ties to even) to obtain \(G_{\mathrm L}\). For \(X=X_0\),
\[
G = \frac1{4{,}096}\begin{pmatrix}3601 & 121\\ 121 & 3722\end{pmatrix}, ~~ E = \begin{pmatrix}-2^{-12} & 0\\ 0 & 0\end{pmatrix},
\]
and \eqref{eq:ratio} gives \(\rho=12{,}972{,}721/7{,}374{,}848\approx1.75905>5/3\). Halving the input scales both \(G\) and \(E\) by \(1/4\), which scales \(W\) by \(1/8\), \(H\) by \(1/32\), and \(\rho\) by \(1/4\).

\begin{table}[htbp]\centering\caption{Evaluation errors for the quintic iteration before and after restoring the exact linear read. The square always reads $G_{\mathrm L}$ and all remaining arithmetic is exact. Each entry reports the Frobenius distance from the exact quintic output divided by $\sqrt2$.}\label{tab:C.1}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}cccc@{}}\toprule
Input & $\rho$ & Linear read of $G_{\mathrm L}$ & Linear read of $G$\\\midrule
\(X_0\) & 1.75905 & \(9.5593\times10^{-5}\) & \(1.0680\times10^{-4}\)\\
\(X_0/2\) & 0.43976 & \(2.1955\times10^{-5}\) & \(3.3376\times10^{-6}\)\\
\bottomrule\end{tabular}\end{table}

As shown in Table~\ref{tab:C.1}, restoring the exact linear read increases the error by about \(11.7\%\) for \(X_0\) but reduces it by about \(84.8\%\) for \(X_0/2\), in exact agreement with Proposition~SM3.1: scaling the input alone reverses the effect.

\section{CPU benchmarks}
\subsection{Solving the joint first-order problem}
This subsection gives the implementation and verification details for Tables~\ref{tab:E.1} and~\ref{tab:1} of the main article.

\textbf{Test problems.} For each store, we fix the first-order perturbation budget at \(\varepsilon_s := u_s\|B_s\|_{\mathrm F}+m\nu_s\), where \(B_s\) is the exact matrix and \(u_s,\nu_s\) are determined by the assigned format. For the first block of each scheme, define \(t_j:=(j-1)/(m-1)\) for \(j=1,\ldots,m\). Equally spaced spectra use \(\lambda_j:=\frac1{16}+\frac{14}{16}t_j\) with FP16 at all stores, whereas endpoint-clustered spectra use \(\lambda_j:=\frac1{16}+\frac{14}{16}\phi(t_j)\) with FP32 at the initial Gram store and FP16 elsewhere, where
\begin{equation}\label{eq:clustering}
\phi(t) :=
\begin{cases}
4t^3, & 0\leq t\leq 1/2,\\
1-4(1-t)^3, & 1/2<t\leq1.
\end{cases}
\end{equation}
Given the polynomial coefficients and rational eigenvalues, we evaluate the scalar polynomials in exact rational arithmetic and then compute the spectral propagation coefficients of Section~3.2 via \textup{(\ref{eq:recurrence})} in outward-rounded interval arithmetic, incorporating the gains from \textup{(\ref{eq:gram-gains})}. All methods share the same budgets and coefficient tables; for \(m\leq16\), every squared coefficient interval is additionally cross-checked in exact rational arithmetic.

\textbf{Solvers.} Let \(r\) denote the number of active sources and \(N\) the number of spectral coordinates, and set \(c_{sq}:=\varepsilon_s k_{sq}\) and \(A_{sq}:=c_{sq}^2\). The original SDP of Juditsky et al.~\cite{jkn} imposes a single semidefinite constraint of order \((r+1)N\). The block SDP permutes it into \(N\) constraints of order \(r+1\) sharing \(\mu\) and \(\xi\), and the SOCP exploits the arrow structure of the blocks in Appendix~A of the main article to obtain \(r\) three-dimensional rotated second-order cones and \(N\) linear inequalities. All three conic formulations use identical scaling and are solved with Clarabel.

The remaining two methods solve \textup{(\ref{eq:primal})} directly. The multiplicative update initializes at uniform weights and iterates
\[
w_q^{+} := \frac{w_q g_q}{\sum_{j=1}^N w_jg_j}, \qquad g_q := \frac12\sum_s\frac{A_{sq}}{\sqrt{(Aw)_s}},
\]
with positive floors safeguarding small denominators and update factors. Algorithm~1 initializes at a vertex maximizing the objective and transfers weight from a minimum-gradient support coordinate to a maximum-gradient coordinate using safeguarded Newton line search. Iteration limits are set to \(5{,}000\) for multiplicative updates and \(500\) for Algorithm~1.

\textbf{Common accuracy check.} For the SDPs we extract spectral weights from the diagonal of the dual output block, and for the SOCP from the dual multipliers of the \(N\) linear inequalities. After clipping negative entries to zero and normalizing, we evaluate \(L=\sum_s\sqrt{\sum_q A_{sq}w_q}\) and, for any \(\alpha\in\Delta_r^\circ\), \(U=\bigl(\max_q\sum_s A_{sq}/\alpha_s\bigr)^{1/2}\). Candidate upper-bound weights \(\alpha\) are obtained from the rescaled source variables of the primal conic solution, when available, and from the spectral weights. We retain the tighter of the two feasible upper bounds. Bounds are evaluated using the conservative endpoints of the coefficient intervals and accounting for floating-point inner-product rounding. Every method must satisfy \((U-L)/U\leq10^{-6}\); if a conic solution fails this external check, the solver tolerance is tightened and the problem is re-solved, with retries included in the reported time.

The largest verified relative gaps across all \(72\) cases were \(9.28\times10^{-7}\) for the SOCP and \(8.73\times10^{-7}\) for Algorithm~1.

\textbf{Timings.} Both benchmarks assume the Gram spectrum is given. Table~\ref{tab:E.1} of the main article starts from precomputed coefficients (measuring model setup, solution, and verification), whereas Table~\ref{tab:1} includes coefficient construction for a single fixed case (PS3-64, equal spacing, FP16 throughout). Each method and order ran in an isolated single-threaded process, with peak resident memory including the interpreter, libraries, inputs, and solver.

\subsection{Finite error certification}

We next test whether the finite error bounds of Section~4 certify more mixed-precision assignments than local baselines and reduce the smallest certified number of FP32 stores. We also measure how often they determine the true minimum \(k^\star\) under the normwise storage model \textup{(\ref{eq:model})}.

\subsubsection{Test spectra and error model}

We use the storage model and normalized tolerance \textup{(\ref{eq:tolerance})} of Section~5.2. For \(m\in\{16,256,4{,}096,16{,}384\}\) and \(b\in\{16,4{,}096\}\), we choose \(d\in\{2,4,16\}\) distinct eigenvalues on \([1/b,1-1/b]\), each of multiplicity \(m/d\). For \(d=2\) we use the interval endpoints. For \(d=4\) and \(16\), set \(t_j:=(j-1)/(d-1)\) for \(j=1,\ldots,d\). Equally spaced and endpoint-clustered eigenvalues are defined by \(\lambda_j:=[1+(b-2)t_j]/b\) and \(\lambda_j:=[1+(b-2)\phi(t_j)]/b\), respectively, with \(\phi\) from \eqref{eq:clustering}. Merging coordinates that share the same eigenvalue pair reduces the optimization dimension to at most \(136\), while full multiplicities are retained for Frobenius norms, budgets, and trace weights.

Each scheme yields \(40\) size--spectrum combinations, giving \(160\) cases in total. Because the first block contains six or seven stores (including the initial Gram matrix), the benchmark spans \(40(2^6+2^6+2^7+2^7)=15{,}360\) precision assignments.

Format parameters are \((u_t,\nu_t)=(2^{-11},2^{-25})\) for FP16 and \((2^{-24},2^{-150})\) for FP32. Every method follows the storage model of Section~4 and checks \(V_t+r_t\leq\Omega_t\) prior to each store; failure of this condition leaves overflow uncertified.

\subsubsection{Comparison methods}

To separate the effects of path cancellation, joint spectral optimization, and quadratic coupling, we compare the following bounds on identical spectra, evaluation orders, and precision assignments. To bracket \(k^\star\) via Corollary~4.8, every method is paired with the same exclusion set \(\mathcal R_\tau\) constructed from rank-one witnesses via Proposition~4.7.

\textbf{Ordinary norm propagation.} Norm inequalities are applied separately to every operation in \textup{(\ref{eq:evaluation})}. Given \(\|\Delta_r\|_{\mathrm F}\leq d_r\), the pre-store error radius is set to
\begin{equation}\label{eq:norm}
r_t := 2|a_t|\,\|B_{i_t}\|_2d_{i_t} + \sum_{r<t}|b_{tr}|d_r + |a_t|d_{i_t}^2,
\end{equation}
after which the local budget and post-store radius follow \textup{(\ref{eq:radii})}, and the final output error is bounded by \(d_S\|X\|_2\).

\textbf{Local spectral bound.} Whenever the same matrix enters both the square and the linear term in a step, consider \(g(B):=aB^2+bB+cI\). For symmetric \(D\),
\[
g(B+D)-g(B) = \left(aB+\frac b2I\right)D + D\left(aB+\frac b2I\right) + aD^2,
\]
so \(\|D\|_{\mathrm F}\leq d_B\) implies
\begin{equation}\label{eq:local}
\|g(B+D)-g(B)\|_{\mathrm F} \leq \max_i|2a\lambda_i(B)+b|\,d_B + |a|d_B^2.
\end{equation}
This retains cancellation within the quadratic step; any additional linear terms involving matrices other than \(B_{i_t}\) are bounded by ordinary norm propagation \eqref{eq:norm}, and if the square and linear terms read different matrices, \eqref{eq:norm} is used for the entire step.

\textbf{Separate spectral bounds.} Write \(h_{t,s,q}:=h_{t,s}(\lambda_i,\lambda_j)\) for \(q=(i,j)\). For each source, signed contributions are accumulated along all paths before taking the maximum gain. The linear error before store \(t\) is bounded by \(\sum_{s<t}v_s\max_q|h_{t,s,q}|\), and the output error by
\[
\mathcal B_{\mathrm{sep}} := \sum_{s=0}^{S}v_s\max_q|k_{sq}|,
\]
with quadratic remainders and local budgets given by \textup{(\ref{eq:radii})}.

\textbf{Minimum-trace weights.} We apply the minimum-trace outer ellipsoid weights of Durieu et al.~\cite{dur} to the individual source ellipsoids. Setting \(Q_s:=v_s^2\operatorname{diag}(k_{s1}^2,\ldots,k_{sN}^2)\), we choose the source weights in \textup{(\ref{eq:dual})} as
\begin{equation}\label{eq:trace}
\alpha_s := \frac{\sqrt{\operatorname{tr}(Q_s)}}{\sum_j\sqrt{\operatorname{tr}(Q_j)}}.
\end{equation}
For intermediate square matrices, \(k_{sq}\) is replaced by \(h_{t,s,q}\). When an eigenvalue \(\lambda_i\) has multiplicity \(n_i\), it contributes \(n_i(n_i+1)/2\) symmetric coordinates within its eigenspace and \(n_in_j\) cross coordinates with a distinct eigenvalue \(\lambda_j\); these multiplicities are included in \eqref{eq:trace}. Before each square and at the output, we take the smaller of the minimum-trace bound and the corresponding separate spectral bound.

\textbf{Joint optimization.} The output-only variant uses separate spectral bounds at intermediate steps and \(\Gamma(v_0,\ldots,v_S)\) at the output; the stepwise variant also uses \(\Gamma_t(v_0,\ldots,v_{t-1})\) before each store. Both retain the quadratic budget \(q_t\).

\textbf{Additional quadratic constraints.} Keeping the intermediate radii from either separate or stepwise joint propagation, we adjoin \eqref{eq:quadratic} at the output and apply Proposition~SM2.1.

\subsubsection{Numerical verification}

The normalized tolerance \(\tau=0.01\) gives \(\tau_{\mathrm{abs}}=0.01\sqrt m\). Squared propagation coefficients are computed in exact rational arithmetic, while radii and upper bounds from \textup{(\ref{eq:dual})} use outward-rounded binary fixed-point arithmetic with \(96\) fractional bits; candidate weights are converted to positive rationals and normalized prior to evaluation.

To check Algorithm~1 within the finite recurrence, we audited \(14{,}050\) nontrivial joint problems for output-only optimization and \(28{,}664\) for stepwise optimization. Two calls in each variant had not reached a relative gap of \(10^{-6}\) after \(500\) exchanges; raising the iteration limit brought both to relative gaps near \(7.1\times10^{-8}\) at iterations \(1{,}339\) and \(1{,}436\), respectively, leaving the certified assignment sets unchanged.

For Section~SM2.1, sequential least squares programming (SLSQP)~\cite{kraft} proposed candidate multipliers \(\zeta_s\) and \(\theta_s\), which were converted to rationals with denominator \(2^{56}\). For each distinct coordinate we formed \eqref{eq:lmi}, subtracted a diagonal margin covering coefficient rounding errors, verified positive definiteness via exact rational Schur complements, and confirmed that the resulting bound met \(\tau_{\mathrm{abs}}\). Relative to separate spectral bounds and stepwise joint propagation, adding quadratic constraints yielded \(277\) and \(147\) additional verified certificates, respectively (the two assignment sets overlap).

For the finite lower bound, we replayed the full nonlinear recurrence along a chosen eigendirection in exact rational arithmetic using the rank-one construction of Proposition~4.7, verifying \textup{(\ref{eq:admissible})} and the format range at every store and checking that \textup{(\ref{eq:lower})} strictly exceeded \(\tau_{\mathrm{abs}}\). Direct constructions excluded \(11{,}096\) assignments, and reusing those witnesses under looser budgets (with all checks re-verified) excluded \(49\) more, forming the common exclusion set \(\mathcal R_\tau\).

\subsubsection{Results}

To trace how each refinement affects a borderline assignment, consider the first block of PS3-64 with \(m=16\) and four distinct eigenvalues \(1/16\), \(17/48\), \(31/48\), and \(15/16\), each of multiplicity four. Only the initial Gram matrix is stored in FP32, with the remaining six matrices in FP16. Comparing the hierarchy in Corollary~4.3, summing separate spectral bounds gives a normalized upper bound of \(0.011879\), joint optimization at the output lowers it to \(0.010266\), and stepwise joint optimization brings it down to \(0.010013\)—still slightly above the tolerance \(0.01\). Adding the quadratic coupling constraints \eqref{eq:quadratic} reduces the bound to \(0.009402\), certifying the assignment. Conversely, for the all-FP16 configuration and every configuration that places the sole FP32 store at one of the other six positions, Proposition~4.7 produces feasible rank-one perturbations with normalized output error exceeding \(0.0105\). Corollary~4.8 therefore yields \(k_{\mathrm{lower}}=k_{\mathrm{upper}}=k^\star=1\): exactly one FP32 store is necessary, and it must protect the initial Gram matrix.

Table~\ref{tab:2} of the main article compares the bounds across all \(160\) cases and \(15{,}360\) assignments. The three components of our framework produce successive gains.
\begin{enumerate}
\item \textit{Cross-step path cancellation (Section~3.1).} Tracking signed contributions along all paths from each source increases the number of certificates from \(843\) for the local spectral bound \eqref{eq:local} to \(2{,}101\) and lowers \(\sum k_{\mathrm{upper}}\) from \(776\) to \(666\).
\item \textit{Joint spectral optimization (Sections~3.3--3.4).} Enforcing a common output direction adds \(120\) certificates and reduces \(k_{\mathrm{upper}}\) by one in \(19\) cases; extending joint optimization to intermediate steps adds \(43\) further certificates and saves one FP32 store in four additional cases (outperforming the minimum-trace ellipsoid heuristic by \(100\) certificates).
\item \textit{Quadratic coupling constraints (Section~SM2.1).} Retaining the dependence of each quadratic remainder on its incoming error via \eqref{eq:quadratic} adds \(147\) more certificates and saves one FP32 store in eight further cases.
\end{enumerate}
Relative to separate spectral bounds alone, the full method certifies \(310\) additional assignments and reduces \(k_{\mathrm{upper}}\) by exactly one store in \(31\) of the \(160\) cases, leaving the remaining \(129\) unchanged.

Table~\ref{tab:E.3} breaks down the outcomes of \textup{(\ref{eq:counts})} by matrix order, using stepwise joint propagation with quadratic constraints for \(k_{\mathrm{upper}}\) and the rank-one exclusion set for \(k_{\mathrm{lower}}\), with \(\Delta k:=k_{\mathrm{upper}}-k_{\mathrm{lower}}\).

\begin{table}[htbp]\centering\caption{Certification outcomes and minimum-count gaps by matrix order. Each order comprises 40 cases and 3,840 precision assignments.}\label{tab:E.3}
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccccccc@{}}\toprule
$m$ & Certified & Excluded & Unresolved & $\Delta k=0$ & $\Delta k=1$ & $\Delta k\ge2$\\\midrule
16 & 1,008 & 2,554 & 278 & 17 & 13 & 10\\
256 & 700 & 2,795 & 345 & 12 & 20 & 8\\
4,096 & 405 & 2,874 & 561 & 8 & 20 & 12\\
16,384 & 298 & 2,922 & 620 & 2 & 20 & 18\\
Total & 2,411 & 11,145 & 1,804 & 39 & 73 & 48\\
\bottomrule\end{tabular}\end{table}

Out of all \(15{,}360\) assignments, \(2{,}411\) were certified with the quadratic constraints, \(11{,}145\) were excluded by feasible rank-one witnesses, and \(1{,}804\) remained unresolved. The lower and upper bounds on \(k^\star\) matched exactly in \(39\) of the \(160\) cases and differed by just one store in another \(73\). As \(m\) increased from \(16\) to \(16{,}384\), exact determinations declined from \(17\) to \(2\) out of \(40\) cases per order. At high stable rank, the normwise budget can scale as \(\sqrt m\) while still permitting concentration in a few spectral directions, so the normalized quadratic budget can likewise grow as \(\sqrt m\) (Section~SM2.2).

\subsection{Independent check of the seven-store assignment}
Table~\ref{tab:check} reports the ungrouped calculation described in Appendix~D.1 of the article.

\begin{table}[htbp]\centering\caption{Independent check of \textup{(\ref{eq:seven})} for $[3/8,3/4]$ and $M=3{,}072$. Bounds rounded upward with $J=1{,}024$, $K=32{,}768$ and no grouping.}\label{tab:check}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}ccc@{}}\toprule Scheme & Separate & Joint\\\midrule
PS2-55 & 0.010922 & 0.009178\\
PS2-64 & 0.006498 & 0.006065\\
PS3-55 & 0.008690 & 0.007390\\
PS3-64 & 0.008036 & 0.007979\\
Maximum & 0.010922 & 0.009178\\\bottomrule\end{tabular}\end{table}

\section{Mixed-precision evaluation on GPUs}

\subsection{Inputs and evaluation paths}

We generated \(88\) distinct inputs on three nodes, each equipped with one NVIDIA GeForce RTX 4090 GPU. The software environment comprised Python 3.12.3, NumPy 2.3.2, PyTorch 2.8.0 and CUDA 12.8. The same device generated each input and computed all corresponding reference, replay and native outputs.

For each \(m\) in Section~5.4, we used \(n=m\) and \(n=2m\). We prescribed uniformly spaced, geometrically spaced, endpoint-clustered and bimodal singular values in \([13/32,23/32]\). Each input was formed from a diagonal matrix by orthogonal transformations based on random signs, permutations and normalized Walsh--Hadamard transforms. For dimensions with odd factor \(3\) or \(7\), we also applied a Householder reflection along the corresponding all-ones vector. The random generator was initialized from the dimensions, the profile index and a seed. We used seed \(100\) for the exhaustive comparison and seeds \(100\) and \(101\) for the larger orders.

Let \(X_0\) denote the generated FP64 matrix and \(X\) its FP16 rounding. We enlarged the prescribed singular value interval by \(\|X-X_0\|_{\mathrm F}+10^{-8}\) at each endpoint to account for quantization and a numerical margin. The enlarged intervals were contained in \([3/8,3/4]\) for all inputs.

Both paths use the same quantized input and the FP64 reference in \textup{(\ref{eq:evaluation-error})}. In storage replay, we round each symmetric matrix to its assigned format and convert it back to FP64 for subsequent arithmetic. In native evaluation, we compute Gram matrices and linear combinations in FP32. For each square and each block's final rectangular product, both operands use the storage format of the symmetric factor, with FP32 accumulation and output. We disable TF32 and reduced-precision FP16 reductions. At each symmetric store, we copy the upper triangle to the lower triangle.

\subsection{Rankings and paired comparisons}

For each assignment, its rank is one plus the number of assignments with a strictly smaller sample maximum. Table~\ref{tab:rank4090} compares the certified assignment \textup{(\ref{eq:seven})} with \textrm{111111100000}. The pooled ranking uses the maximum over all \(96\) input--scheme pairs for each assignment.

\begin{table}[htbp]\centering
\caption{Ranks among the \(792\) assignments with seven FP32 stores. Each fixed order comprises eight inputs and four schemes.}
\label{tab:rank4090}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
&\multicolumn{2}{c}{Storage replay}&\multicolumn{2}{c}{Native evaluation}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
\(m\)&First seven&Certified&First seven&Certified\\
\midrule
256&38&21&37&29\\
512&24&32&25&33\\
1,024&43&26&45&27\\
\midrule
All&35&29&35&30\\
\bottomrule
\end{tabular}
\end{table}

At the four larger orders, we evaluated seven assignments on the same \(256\) input--scheme pairs. Table~\ref{tab:masks4090} gives the errors for both paths. For a comparison assignment \(\pi\), we compute the relative reduction on each pair as \(1-e_{\mathrm{eval}}(\pi^\star)/e_{\mathrm{eval}}(\pi)\) and take the median over pairs. Here \(\pi^\star\) denotes the fixed assignment in \textup{(\ref{eq:seven})} at every order, including \(m=4{,}096\).

\begin{table}[htbp]\centering
\caption{Normalized evaluation errors on \(64\) inputs and four schemes per assignment. The masks list the stores in evaluation order, with \(1\) denoting FP32.}
\label{tab:masks4090}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
& &\multicolumn{2}{c}{Storage replay}&\multicolumn{2}{c}{Native evaluation}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Assignment&FP32&Median&Maximum&Median&Maximum\\
\midrule
\textrm{000000000000} & 0 & 0.0015150 & 0.0061095 & 0.0016244 & 0.0063274\\
\textrm{111110100000} & 6 & 0.0003992 & 0.0011225 & 0.0004791 & 0.0011350\\
\textrm{111111100000} & 7 & 0.0003645 & 0.0011075 & 0.0004507 & 0.0011259\\
\textrm{111110110000} & 7 & 0.0003145 & 0.0011701 & 0.0004094 & 0.0011762\\
\textrm{111111110000} & 8 & 0.0002963 & 0.0011559 & 0.0003958 & 0.0011677\\
\textrm{111111111101} & 11 & 0.0000345 & 0.0000899 & 0.0000357 & 0.0000912\\
\textrm{111111111111} & 12 & 0.0000001 & 0.0000003 & 0.0000070 & 0.0000289\\
\bottomrule
\end{tabular}
\end{table}

Relative to all-FP16 storage, the selected assignment reduced the native error in \(255\) of \(256\) pairs, with a median relative reduction of \(75.31\%\). Relative to the first-seven assignment, it reduced the error in \(180\) pairs on each path. The median paired reductions were \(9.03\%\) in storage replay and \(6.05\%\) in native evaluation. All seven assignments met the tolerance on both paths.

The two comparisons comprise \(24\times792\times4\times2=152{,}064\) and \(64\times7\times4\times2=3{,}584\) evaluations, respectively. All outputs were finite.

\end{document}